\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,xcolor,tikz}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{titlesec,needspace,graphicx}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{HTML}{202A34}
\definecolor{teal}{HTML}{235C65}
\definecolor{muted}{HTML}{606A73}
\definecolor{pale}{HTML}{EAF1F1}
\definecolor{tileA}{HTML}{D9E7EF}
\definecolor{tileB}{HTML}{DDE9D9}
\definecolor{hole}{HTML}{E6BB73}
\hypersetup{pdftitle={Rectangle Breaking in Rectangular Grids},pdfauthor={Frédéric D. W. Heidenthal-König},pdflang={en}}
\titlespacing*{\section}{0pt}{2ex plus .3ex minus .2ex}{.85ex plus .1ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\LB}{L(m,n)}

\newcommand{\core}{\mathcal K}
\title{Rectangle Breaking in Rectangular Grids}
\author{F. D. W. H. K.\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{12 December 2026\\[.5ex]{\small FIRST DRAFT}}
\begin{document}
\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[anchor=north west,align=left,font=\footnotesize\sffamily,text=black!80] at ([xshift=10mm,yshift=-8mm]current page.north west) {\textit{Déposé le 13 décembre 2026}.\\ Aventures \textit{et} Side Quests.};
\end{tikzpicture}
\begin{abstract}
Let $S(m,n)$ be the minimum number of unit edges whose removal destroys every axis-parallel rectangular outline in an $m\times n$ grid of unit cells. We extend the square-grid investigation to arbitrary positive rectangular dimensions. A component-counting identity records the excess of a deletion set above two thirds of the area. For the shorter side at least five, the exact minimum is $1+\lfloor 2mn/3\rfloor$ with one additional unit when $mn\equiv1\pmod3$ and at least one side is odd. For shorter sides one, two, three and four, the respective values are $\ell$, $\lceil3\ell/2\rceil$, $2\ell+1$ and $\lceil30\ell/11\rceil$, where $\ell$ is the longer side. The argument combines explicit periodic constructions with exact finite-state column transfer. For both dimensions at least eighteen, a single six-periodic L-tromino pattern admits optimal completions after repair within a boundary band of at most six cells, allowing a suitable phase and exchange of axes. For shorter sides seven through seventeen, a weaker local criterion supplies the remaining periodic families and finite boards. A further existence theorem shows that every positive rectangular size admits an optimal L-tromino and opened-boundary-singleton construction. At height four, an explicit eleven-column block and a finite integer-potential certificate give a second proof of the ceiling formula and identify eleven as its least eventual additive period. All finite data and verification procedures are supplied.
\end{abstract}
\vfill
% Frontispiece: the evaluation domain in the positive integer quadrant.
% The four grey levels encode min(m,n)=1--3, 4, 5--6, and >=7.
% Adjust the width below to change the title-page scale.
\begin{center}
\includegraphics[width=0.56\linewidth]{Full_Domain_Frontispiece.png}
\end{center}
\vfill
\clearpage
\section{Introduction}
Gardner's discussion of rectangle breaking in \emph{Mathematical Carnival} \cite[pp.~118--120]{gardner} distinguishes the elimination of all rectangles, including squares, from square-only elimination. The square-grid investigation \cite{square} gives, for positive integers $n$,
\begin{equation}\label{eq:square}
 a(n)=1+\left\lfloor\frac{2n^2}{3}\right\rfloor+
 \ind_{\{n>1,\,\gcd(n,6)=1\}}.
\end{equation}
The present investigation began with a restriction question: what can an optimal square construction tell us about a smaller rectangular board? A second question was whether the square's periodic extension could act independently in the two coordinates. A third was to regard the rectangle in the contexts of both its smaller and its larger square. A fourth introduced a freely translated rectangular window inside a much larger solved square. These questions led to boundary accounting, fixed-width repair, and eventually to a separate treatment of the narrow strips.

The general rectangle-elimination problem is not new. Dreyer and Biedl \cite{db} treat the two elimination problems in grids. Niu and Tang \cite{ntconf,ntjournal} study the rectangle-eliminating number $S(n,m)$ using periodic sampling, decomposition and hybrid constructions. The accessible journal abstract and highlights report exact values for heights one, two and three and nearly tight bounds at height five. The present manuscript provides a certificate-based evaluation for all positive dimensions, rather than claiming priority for these or other results. The complete earlier texts remain to be compared.

During technical review on 12 December 2026, two further results emerged: existence of an optimal tiling construction at every size and a separate gluing and potential argument for height four. These are presented in Sections~\ref{sec:optimaltiling} and \ref{sec:heightfour}.

\section{Definition and results}
The board $G_{m,n}$ has vertices $\{0,\ldots,m\}\times\{0,\ldots,n\}$ and edges between lattice neighbours. Thus $m$ is the horizontal cell count and $n$ the vertical cell count. Write $A=mn$, $h=\min(m,n)$ and $\ell=\max(m,n)$. A deletion set $D\subseteq E(G_{m,n})$ is rectangle-eliminating when $D\cap\partial R\ne\varnothing$ for each nondegenerate axis-parallel lattice rectangle $R$ in the board. In particular squares are included. Set
\[
 S(m,n)=\min\{|D|:D\text{ is rectangle-eliminating in }G_{m,n}\}.
\]
The number of candidate edges is $2mn+m+n$, and the number of rectangular outlines is $\binom{m+1}{2}\binom{n+1}{2}$. By symmetry $S(m,n)=S(n,m)$, and $S(n,n)=a(n)$.
Define
\begin{equation}\label{eq:eps}
 \varepsilon(m,n)=\ind_{\{mn\equiv1\pmod3,\,\text{at least one of }m,n\text{ odd}\}},\qquad
 \LB=1+\left\lfloor\frac{2mn}{3}\right\rfloor+\varepsilon(m,n).
\end{equation}
\begin{theorem}[Exact rectangular values]\label{thm:main}
For all positive integers $m,n$,
\begin{equation}\label{eq:main}
\boxed{S(m,n)=\begin{cases}
\ell,&h=1,\\
\lceil 3\ell/2\rceil,&h=2,\\
2\ell+1,&h=3,\\
\lceil30\ell/11\rceil,&h=4,\\
\LB,&h\ge5.
\end{cases}}
\end{equation}
\end{theorem}
The formula for $h=3$ also equals $\LB$; its separate entry records the narrow-strip proof. At $h=4$ the excess over $2mn/3$ is not bounded independently of the length.

\begin{theorem}[One periodic interior]\label{thm:bulk}
There is a six-periodic L-tromino tiling of the plane such that every board with $m,n\ge18$ admits an optimal rectangle-eliminating construction preserving every tile of a suitably translated copy of this tiling that meets a protected rectangular core. The core is obtained by discarding a band of width $b\le6$ from the boundary. Exchanging the axes of the tiling is permitted. The assertion is existential in the translation phase, and neither the threshold nor the repair width is asserted to be minimal.
\end{theorem}
Theorem~\ref{thm:main} uses arbitrary edge deletions. Its upper bound for $h\ge7$ is achieved by constructions of a particular form, but no restriction of the optimization problem is imposed. Theorems~\ref{thm:main} and \ref{thm:bulk} have fixed finite verification components. The complete certificate data appear in the appendices and in the companion machine-readable files.

\begin{theorem}[Universal optimal-tiling existence]\label{thm:optimaltiling}
For every positive rectangular grid, there exists a rectangle-eliminating deletion set attaining $S(m,n)$ that is obtained from a partition into L-trominoes and boundary singletons. Delete the two shared internal edges of each L-tromino and one exterior edge of each singleton, selected in north, west, east, south order among the available exterior edges.
\end{theorem}
This theorem is existential, not a classification of all optimal deletion sets. Its proof in Section~\ref{sec:optimaltiling} uses the unrestricted value in Theorem~\ref{thm:main}; no tiling assumption is used to prove the unrestricted minimum.

\section{Component accounting and necessity}\label{sec:lower}
For a rectangle-eliminating set $D$ of size $d$, form the auxiliary multigraph on the $A$ unit cells and one exterior vertex. Each deleted edge joins the two incident regions, with a deleted boundary edge joining a cell to the exterior. Let $E$ denote the number of cells in the exterior component, $c$ the number of non-exterior components, and $\beta$ the cycle rank of this multigraph (parallel edges are counted). Every non-exterior component $C$ contains at least three cells: a one-cell component or a connected two-cell component would have an intact rectangular perimeter. Also $E\ge1$, since the outer perimeter must be broken. Define
\[
 \sigma=\sum_{C\text{ non-exterior}}(|C|-3),\qquad \Delta(D)=3d-2A.
\]
\Needspace{7\baselineskip}
\begin{proposition}[Defect identity]\label{prop:defect}
For every rectangle-eliminating deletion set,
\begin{equation}\label{eq:defect}
 \boxed{\Delta(D)=E+\sigma+3\beta.}
\end{equation}
\end{proposition}
\begin{proof}
The components partition the cells, giving $A=E+3c+\sigma$. There are $A+1$ vertices and $c+1$ connected components in the auxiliary multigraph, so $\beta=d-(A+1)+(c+1)=d-A+c$. Substituting in $3d-2A$ proves the identity.
\end{proof}
In particular $\sigma,\beta\ge0$ and $E\ge1$. Thus $d\ge\lceil(2A+1)/3\rceil=1+\lfloor2A/3\rfloor$ for every integral area $A$. The equality case when $A\equiv1\pmod3$ is rigid: it requires $E=1$, $\sigma=\beta=0$. Every non-exterior component then consists of three connected cells; a straight triple would itself have a retained rectangle, so it must be an L-tromino.
\Needspace{7\baselineskip}
\begin{lemma}[Odd-side obstruction]\label{lem:odd}
Adapted from Reid \cite[Proposition~3.2(a), Fig.~3.3]{reid}. Suppose a rectangular board is partitioned into L-trominoes and singletons, and every cell on a side of odd length belongs to an L-tromino. Then two L-trominoes together form a $2\times3$ rectangle, up to rotation.
\end{lemma}
\begin{proof}
Every L meeting that side occupies one or two of its cells. Some L must occupy exactly one. With the side at $y=0$ and the inward direction positive, rotate and reflect so that this tile comprises $(0,0),(0,1),(1,1)$. Cell $(1,0)$ belongs to another L, and its left and inward neighbours are occupied, while its outward neighbour is outside the board. It must connect to $(2,0)$; the only completion of an L is $(2,1)$. If either required cell is unavailable, the partition is impossible. Otherwise the two tiles form the claimed rectangle.
\end{proof}
\begin{center}
\begin{tikzpicture}[x=7mm,y=-7mm]
\fill[tileA] (0,0) rectangle (1,2);\fill[tileA] (1,1) rectangle (2,2);
\draw[ink,thick] (0,0)--(1,0)--(1,1)--(2,1)--(2,2)--(0,2)--cycle;
\draw[muted,dashed] (1,0) rectangle (2,1);\draw[ink] (-.15,0)--(3.1,0);
\node at (.5,.5){$A$};\node at (1.5,.5){$?$};
\draw[->,thick,teal] (3.35,1)--(4.5,1);
\begin{scope}[shift={(5,0)}]
\fill[tileA] (0,0) rectangle (1,2);\fill[tileA] (1,1) rectangle (2,2);
\fill[tileB] (1,0) rectangle (3,1);\fill[tileB] (2,1) rectangle (3,2);
\draw[ink,thick] (0,0) rectangle (3,2);\draw[ink] (1,0)--(1,1)--(2,1)--(2,2);
\node at (.5,.5){$A$};\node at (2.5,.5){$B$};\end{scope}
\end{tikzpicture}
\par\smallskip\small The forced complementary pair along an odd side.
\end{center}
\Needspace{7\baselineskip}
\begin{proposition}[General lower bound]\label{prop:lower}
For $m,n\ge2$, $S(m,n)\ge\LB$.
\end{proposition}
\begin{proof}
The ordinary bound follows from Proposition~\ref{prop:defect}. Assume $A\equiv1\pmod3$ and at least one side length is odd. Equality in that bound would give one exterior cell and L-trominoes for all other components. The exterior cell lies on the boundary. Of the two opposite parallel sides of odd length, at least one avoids it, since both dimensions are at least two. Lemma~\ref{lem:odd} forces two L components forming a rectangle. Every perimeter edge of their union separates distinct auxiliary components (or meets the exterior), and thus is retained. This contradicts rectangle elimination. The ordinary lower bound must increase by at least one.
\end{proof}
The desired upper bounds for $h\ge5$ correspond to the following constant budget:
\begin{equation}\label{eq:budget}
 e_*(m,n):=3\LB-2mn=\begin{cases}
 3,&mn\equiv0\pmod3,\\
 2,&mn\equiv2\pmod3,\\
 1,&mn\equiv1\pmod3,\ m,n\text{ even},\\
 4,&mn\equiv1\pmod3,\ \text{at least one side odd}.
 \end{cases}
\end{equation}
Unlike the square case, the residue $mn\equiv2\pmod3$ is now possible.

\section{The construction calculus}\label{sec:calculus}
\subsection{Restriction, gluing and extension}
A rectangular subgrid inherits a valid deletion set from any rectangle-eliminating host: every rectangle in the subgrid was also a rectangle in the host. This restriction does not imply optimality. Conversely, two rectangle-eliminating boards of equal height can be placed side by side if their common seam is entirely retained in both. Any surviving rectangle crossing the seam would contain a smaller surviving rectangle on one side of the seam. The union is therefore rectangle-eliminating, its deletion count and area add, and
\begin{equation}\label{eq:glue}
 \Delta(D_1\oplus D_2)=\Delta(D_1)+\Delta(D_2).
\end{equation}
Transposition, rotation and reflection preserve rectangle elimination and the deletion count.

The square paper uses a partition into L-trominoes and $e>0$ boundary singleton cells. Delete the two shared internal edges of each L and one exterior edge of each singleton. No other edges are deleted. Whenever this is rectangle-eliminating, $E=e$ and $\sigma=\beta=0$, so its cost is
\begin{equation}\label{eq:cost}
 d=2(A-e)/3+e=(2A+e)/3.
\end{equation}
For instance, for even $n$ not divisible by three the square construction has one opening. Orient it away from two joining sides. Two or three copies glued along intact seams attain the lower bound, giving $S(n,2n)=2a(n)$ and $S(n,3n)=3a(n)$. This provides exact rectangular families directly from the smaller square.

An independently repeatable six-cell band gives another operation: extend horizontally or vertically while retaining the fixed margins. The square argument's locality proof already matches the two coordinates independently. For sufficiently large boards of equal residue modulo six, its six templates therefore give rectangles with the same singleton count as the corresponding square. More generally, whenever a family attains~\eqref{eq:budget} and admits independent repetition, it has
\begin{equation}\label{eq:increments}
 S(m+6,n)-S(m,n)=4n,\qquad S(m,n+6)-S(m,n)=4m.
\end{equation}
The diagonal recurrence in the square paper, $a(n+6)-a(n)=8n+24$ for $n\ge2$, is recovered from the two increments in the ranges where both apply.

\subsection{A moving window in a periodic host}
Let $D_o$ be a deletion set of a solved $o\times o$ board, with $o\ge\max(m,n)$. A window positioned at $(x,y)$ inherits the cost
\[
 C_o(m,n;x,y)=|D_o\cap E(W_{m,n}(x,y))|,
\]
where $W_{m,n}(x,y)$ includes its perimeter edges. The two square anchors $n^2$ and $m^2$ are thus supplemented by a large host, within which position and phase can be varied. In a host of L-trominoes and opened boundary singletons, all bounded components of a restricted rectangle are complete Ls. Indeed, any nonempty proper intersection with a tile has an internal deleted tile edge reaching the new exterior, and each connected fragment of such an intersection reaches the exterior. Thus $\sigma=0$ in~\eqref{eq:defect} for the restriction. If a corner cuts both arms of an elbow while retaining the elbow cell, two auxiliary edges reach the exterior and contribute one to $\beta$. A full-width single strip restriction has no such double exit from one tile. Hence for arbitrary windows the exact account is
\begin{equation}\label{eq:windowdef}
 3C_o-2mn=E+3\beta.
\end{equation}

In the infinite six-periodic bulk used below, every L supplies one deleted horizontal and one deleted vertical edge. Averaging over all 36 translation phases therefore assigns density $1/3$ to each edge orientation. Each window is a valid inherited configuration: all its outlines occur in the bulk, whose five-edge-run and complementary-pair exclusions prevent a surviving rectangle. Consequently
\begin{equation}\label{eq:average}
 \boxed{\langle C(m,n)\rangle=\frac{2mn+m+n}{3},\qquad
 \langle3C(m,n)-2mn\rangle=m+n.}
\end{equation}
Here the average is a uniform phase average in the infinite bulk, not an average over windows touching the boundary of a finite host. In this bulk every horizontal and vertical grid line has exactly two deleted edges per period of six. To see this, a cyclic period with fewer than two deletions would contain five retained consecutive edges; the average of two across the parallel lines forces equality for each line. For $m,n\equiv0\pmod6$, every phase therefore attains the average in~\eqref{eq:average}. This inherited cost need not be optimal: for $18\times12$ it is 154, while the construction in Section~\ref{sec:repair} attains 145.

\subsection{Boundary repair}
The inherited cost often includes an extensive boundary contribution, even though optimal constructions for large boards have only a constant defect. The next question is whether this excess can be removed without altering the central tiling. A repair of width $b$ will mean that every original host tile meeting
\begin{equation}\label{eq:core}
 \core_b=\{(x,y):b\le x<m-b,\ b\le y<n-b\}
\end{equation}
remains intact as a tile of the new construction. A tile meeting the core can extend into the permitted repair band; its entire placement is then fixed. This is stronger than agreement of symbols only at core cells. The phases of the original tiling may be chosen separately for different boards.

\section{Local construction criteria}\label{sec:criteria}
Use the alphabet \texttt{N,E,S,W,.,o}, with coordinates $x$ increasing to the right and $y$ downwards. A letter identifies the elbow cell of an L-tromino with the indicated two arm offsets:
\[
\begin{array}{c|cc}
\texttt{N}&(0,-1)&(1,0)\\
\texttt{E}&(1,0)&(0,1)\\
\texttt{S}&(0,1)&(-1,0)\\
\texttt{W}&(-1,0)&(0,-1)
\end{array}
\]
A dot is an arm cell and \texttt{o} a boundary singleton. Each cell must occur in exactly one tile or singleton. Delete each shared elbow--arm edge and one exterior edge of each singleton, chosen in priority order north, west, east, south among available edges. This fixes the deletion set completely. In the next two lemmas assume such a partition with $e>0$ and both board dimensions greater than four.
\Needspace{7\baselineskip}
\begin{lemma}[Two-dimensional local criterion]\label{lem:large}
Suppose that no interior horizontal or vertical grid line contains five consecutive retained edges, and that no two Ls together form a $2\times3$ or $3\times2$ rectangle. Then the construction is rectangle-eliminating.
\end{lemma}
\begin{proof}
The full-board perimeter is broken by a singleton opening. Every other rectangle has at least one interior side in a direction of any full-board span, so a surviving one cannot have full width or height. It must have both dimensions at most four, by the run restriction. Its enclosed cells cannot contain only part of an L: the two deleted internal edges connect all three cells and a cut of this connected tile creates a deleted perimeter edge. Nor can it contain an opened singleton, whose exterior deletion would be on its perimeter. The enclosed cells would thus be a union of whole Ls, of area divisible by three. Two even dimensions at most four cannot give such an area. An odd side forces a forbidden complementary pair by Lemma~\ref{lem:odd}.
\end{proof}
For long narrow boards, the preceding criterion can be unnecessarily restrictive in the vertical direction. The following alternative retains a finite locality test along the horizontal direction without demanding short vertical runs.
\Needspace{7\baselineskip}
\begin{lemma}[Fixed-height local criterion]\label{lem:strip}
Suppose that (i) each run of five consecutive edges on an interior horizontal line contains a deletion; (ii) every interior vertical line has at least one deletion along its full height; and (iii) every rectangle of width at most four, of any height, has a deleted perimeter edge. Then the construction is rectangle-eliminating.
\end{lemma}
\begin{proof}
The full-board perimeter is broken. Every other full-height rectangle has an interior vertical side, excluded by (ii). Every remaining rectangle has an interior horizontal side; if it survives, (i) bounds its width by four. Condition (iii) then excludes it.
\end{proof}

\section{Finite certificates and their propagation}\label{sec:periodic}
Let a base matrix have width $w$ and height $t$. For a horizontal repeat band beginning at column $a_x$, require $a_x>0$ and $b_x=w-a_x-6>0$. Split each row into a prefix, a six-symbol middle word, and a suffix. Repeat the middle word $p\ge1$ times. In a two-dimensional family do the same in the vertical direction, beginning at row $a_y$, with $b_y=t-a_y-6>0$ and $q\ge1$. The expanded dimensions are
\begin{equation}\label{eq:expansion}
 m=a_x+6p+b_x,\qquad n=a_y+6q+b_y.
\end{equation}
For a strip family $n=t$ remains fixed. All singleton symbols must lie outside every repeated band. Call the expansion with two repetitions in each repeated direction the \emph{two-period prototype}.
\Needspace{7\baselineskip}
\begin{lemma}[Locality of six-period expansion]\label{lem:local}
Every window of at most six consecutive cell positions in a repeated coordinate, with its boundary incidence flags, occurs in the corresponding two-period prototype. In a two-dimensional expansion the matches can be chosen independently on the two axes.
\end{lemma}
\begin{proof}
Such a window cannot meet both fixed margins, since the intervening band has at least six positions. A window inside a fixed margin occurs in the same margin of the prototype. If it crosses a margin seam, its symbols agree with those at that seam of the prototype because the initial and terminal period blocks agree. If wholly in the repeated band, its starting phase occurs in the first six-position block of the two-period prototype, with enough room to fit the entire window. These matches preserve incidence with the exterior (the margins are nonempty). In two dimensions take the Cartesian product of the matches; the two coordinate maps agree with the base-matrix indices on the selected cells. In a strip the entire unchanged vertical coordinate is available.
\end{proof}
\Needspace{7\baselineskip}
\begin{proposition}[Propagation of certificates]\label{prop:propagate}
Suppose that the two-period prototype is a valid L-tromino/singleton partition with $e=e_*(w,t)$ and satisfies Lemma~\ref{lem:large} for a two-dimensional family, or Lemma~\ref{lem:strip} for a fixed-height family. Suppose also that no singleton lies in a repeated band of the base. Then all expansions have the same singleton count and attain the lower bound~\eqref{eq:eps}.
\end{proposition}
\begin{proof}
Coverage, overlaps, off-board arms and arm symbols are detected in at most three positions in each coordinate. Singleton boundary placement uses boundary flags. For the two-dimensional criterion a complementary pair is detected in its $2\times3$ or $3\times2$ block, and a horizontal or vertical run by a $2\times5$ or $5\times2$ cell window. Thus every such failure would occur in the prototype by Lemma~\ref{lem:local}.

For the fixed-height criterion the horizontal run tests require at most five columns, and the full-height vertical side test requires at most two. Testing a rectangle of width at most four uses all of the fixed height and at most six consecutive columns: its own columns and, where present, the neighbouring column on either side. This halo determines the deleted edges along its vertical perimeter, with boundary incidences determining openings at the exterior. The same window determines its horizontal sides. Hence a failure of any of the strip tests would occur in the prototype. This explains why the window bound for strip propagation is six rather than five.

The singleton count is preserved because no repeated row or column contains a singleton. Adding six to a repeated dimension preserves both parity and the area modulo three, so $e_*$ is unchanged. Lemmas~\ref{lem:large} and \ref{lem:strip}, together with~\eqref{eq:cost}, yield the desired optimal cost.
\end{proof}

\section{One bulk and all large rectangles}\label{sec:repair}
The bulk used throughout the repair investigation is the six-periodic interior of the residue-zero square template. With the elbow convention above, it is the infinite tiling obtained by repeating the following block in both directions:
\begin{center}
{\ttfamily\begin{tabular}{@{}l@{}}
.S.N..\\
..E..W\\
W...S.\\
.N...E\\
E..W..\\
..S.N.\\
\end{tabular}}
\end{center}
A phase $(p_x,p_y)$ assigns the symbol at indices $(y+p_y,x+p_x)$ modulo six. The block is interpreted on the infinite cell lattice, not as a finite board with open margins. The companion consistency check verifies its tiling, run and complementary-pair conditions on the periodic lattice. These local conditions also justify the use of this bulk in~\eqref{eq:average}.

The initial boundary-repair experiments kept all host tiles meeting the core~\eqref{eq:core} fixed and searched only for a completion. Eight finite repairs were recorded; five admitted two-dimensional periodic expansion. For the $18\times12$ example, with phase $(3,3)$ and band width $2$, the inherited cost is 154 and the repaired cost is 145. There are 46 protected tiles; 25 old deletions are restored and 16 new deletions introduced. This is a replacement of boundary geometry rather than a simple removal of redundant deletions.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.8mm,y=-3.8mm,line width=.45pt]
\begin{scope}[shift={(0,0)}]
\fill[pale] (2,2) rectangle (16,10);
\draw[ink] (0,0)--(1,0) (2,0)--(3,0) (3,0)--(4,0) (5,0)--(6,0) (6,0)--(7,0) (8,0)--(9,0) (9,0)--(10,0) (11,0)--(12,0) (12,0)--(13,0) (14,0)--(15,0) (15,0)--(16,0) (17,0)--(18,0) (1,1)--(2,1) (3,1)--(4,1) (4,1)--(5,1) (5,1)--(6,1) (7,1)--(8,1) (9,1)--(10,1) (10,1)--(11,1) (11,1)--(12,1) (13,1)--(14,1) (15,1)--(16,1) (16,1)--(17,1) (17,1)--(18,1) (0,2)--(1,2) (2,2)--(3,2) (4,2)--(5,2) (5,2)--(6,2) (6,2)--(7,2) (8,2)--(9,2) (10,2)--(11,2) (11,2)--(12,2) (12,2)--(13,2) (14,2)--(15,2) (16,2)--(17,2) (17,2)--(18,2) (1,3)--(2,3) (2,3)--(3,3) (3,3)--(4,3) (4,3)--(5,3) (7,3)--(8,3) (8,3)--(9,3) (9,3)--(10,3) (10,3)--(11,3) (13,3)--(14,3) (14,3)--(15,3) (15,3)--(16,3) (16,3)--(17,3) (0,4)--(1,4) (1,4)--(2,4) (3,4)--(4,4) (5,4)--(6,4) (6,4)--(7,4) (7,4)--(8,4) (9,4)--(10,4) (11,4)--(12,4) (12,4)--(13,4) (13,4)--(14,4) (15,4)--(16,4) (17,4)--(18,4) (0,5)--(1,5) (1,5)--(2,5) (2,5)--(3,5) (4,5)--(5,5) (6,5)--(7,5) (7,5)--(8,5) (8,5)--(9,5) (10,5)--(11,5) (12,5)--(13,5) (13,5)--(14,5) (14,5)--(15,5) (16,5)--(17,5) (0,6)--(1,6) (2,6)--(3,6) (3,6)--(4,6) (5,6)--(6,6) (6,6)--(7,6) (8,6)--(9,6) (9,6)--(10,6) (11,6)--(12,6) (12,6)--(13,6) (14,6)--(15,6) (15,6)--(16,6) (17,6)--(18,6) (1,7)--(2,7) (3,7)--(4,7) (4,7)--(5,7) (5,7)--(6,7) (7,7)--(8,7) (9,7)--(10,7) (10,7)--(11,7) (11,7)--(12,7) (13,7)--(14,7) (15,7)--(16,7) (16,7)--(17,7) (17,7)--(18,7) (0,8)--(1,8) (2,8)--(3,8) (4,8)--(5,8) (5,8)--(6,8) (6,8)--(7,8) (8,8)--(9,8) (10,8)--(11,8) (11,8)--(12,8) (12,8)--(13,8) (14,8)--(15,8) (16,8)--(17,8) (17,8)--(18,8) (1,9)--(2,9) (2,9)--(3,9) (3,9)--(4,9) (4,9)--(5,9) (7,9)--(8,9) (8,9)--(9,9) (9,9)--(10,9) (10,9)--(11,9) (13,9)--(14,9) (14,9)--(15,9) (15,9)--(16,9) (16,9)--(17,9) (0,10)--(1,10) (1,10)--(2,10) (3,10)--(4,10) (5,10)--(6,10) (6,10)--(7,10) (7,10)--(8,10) (9,10)--(10,10) (11,10)--(12,10) (12,10)--(13,10) (13,10)--(14,10) (15,10)--(16,10) (17,10)--(18,10) (0,11)--(1,11) (1,11)--(2,11) (2,11)--(3,11) (4,11)--(5,11) (6,11)--(7,11) (7,11)--(8,11) (8,11)--(9,11) (10,11)--(11,11) (12,11)--(13,11) (13,11)--(14,11) (14,11)--(15,11) (16,11)--(17,11) (0,12)--(1,12) (2,12)--(3,12) (3,12)--(4,12) (5,12)--(6,12) (6,12)--(7,12) (8,12)--(9,12) (9,12)--(10,12) (11,12)--(12,12) (12,12)--(13,12) (14,12)--(15,12) (15,12)--(16,12) (17,12)--(18,12) (0,0)--(0,1) (0,2)--(0,3) (0,3)--(0,4) (0,5)--(0,6) (0,6)--(0,7) (0,8)--(0,9) (0,9)--(0,10) (0,11)--(0,12) (1,0)--(1,1) (1,1)--(1,2) (1,2)--(1,3) (1,4)--(1,5) (1,6)--(1,7) (1,7)--(1,8) (1,8)--(1,9) (1,10)--(1,11) (2,0)--(2,1) (2,1)--(2,2) (2,3)--(2,4) (2,5)--(2,6) (2,6)--(2,7) (2,7)--(2,8) (2,9)--(2,10) (2,11)--(2,12) (3,1)--(3,2) (3,2)--(3,3) (3,3)--(3,4) (3,4)--(3,5) (3,7)--(3,8) (3,8)--(3,9) (3,9)--(3,10) (3,10)--(3,11) (4,0)--(4,1) (4,2)--(4,3) (4,4)--(4,5) (4,5)--(4,6) (4,6)--(4,7) (4,8)--(4,9) (4,10)--(4,11) (4,11)--(4,12) (5,1)--(5,2) (5,3)--(5,4) (5,4)--(5,5) (5,5)--(5,6) (5,7)--(5,8) (5,9)--(5,10) (5,10)--(5,11) (5,11)--(5,12) (6,0)--(6,1) (6,2)--(6,3) (6,3)--(6,4) (6,5)--(6,6) (6,6)--(6,7) (6,8)--(6,9) (6,9)--(6,10) (6,11)--(6,12) (7,0)--(7,1) (7,1)--(7,2) (7,2)--(7,3) (7,4)--(7,5) (7,6)--(7,7) (7,7)--(7,8) (7,8)--(7,9) (7,10)--(7,11) (8,0)--(8,1) (8,1)--(8,2) (8,3)--(8,4) (8,5)--(8,6) (8,6)--(8,7) (8,7)--(8,8) (8,9)--(8,10) (8,11)--(8,12) (9,1)--(9,2) (9,2)--(9,3) (9,3)--(9,4) (9,4)--(9,5) (9,7)--(9,8) (9,8)--(9,9) (9,9)--(9,10) (9,10)--(9,11) (10,0)--(10,1) (10,2)--(10,3) (10,4)--(10,5) (10,5)--(10,6) (10,6)--(10,7) (10,8)--(10,9) (10,10)--(10,11) (10,11)--(10,12) (11,1)--(11,2) (11,3)--(11,4) (11,4)--(11,5) (11,5)--(11,6) (11,7)--(11,8) (11,9)--(11,10) (11,10)--(11,11) (11,11)--(11,12) (12,0)--(12,1) (12,2)--(12,3) (12,3)--(12,4) (12,5)--(12,6) (12,6)--(12,7) (12,8)--(12,9) (12,9)--(12,10) (12,11)--(12,12) (13,0)--(13,1) (13,1)--(13,2) (13,2)--(13,3) (13,4)--(13,5) (13,6)--(13,7) (13,7)--(13,8) (13,8)--(13,9) (13,10)--(13,11) (14,0)--(14,1) (14,1)--(14,2) (14,3)--(14,4) (14,5)--(14,6) (14,6)--(14,7) (14,7)--(14,8) (14,9)--(14,10) (14,11)--(14,12) (15,1)--(15,2) (15,2)--(15,3) (15,3)--(15,4) (15,4)--(15,5) (15,7)--(15,8) (15,8)--(15,9) (15,9)--(15,10) (15,10)--(15,11) (16,0)--(16,1) (16,2)--(16,3) (16,4)--(16,5) (16,5)--(16,6) (16,6)--(16,7) (16,8)--(16,9) (16,10)--(16,11) (16,11)--(16,12) (17,1)--(17,2) (17,3)--(17,4) (17,4)--(17,5) (17,5)--(17,6) (17,7)--(17,8) (17,9)--(17,10) (17,10)--(17,11) (17,11)--(17,12) (18,0)--(18,1) (18,2)--(18,3) (18,3)--(18,4) (18,5)--(18,6) (18,6)--(18,7) (18,8)--(18,9) (18,9)--(18,10) (18,11)--(18,12) ;
\draw[teal,dashed,line width=.6pt] (2,2) rectangle (16,10);
\node[font=\small,anchor=north] at (9.0,12.5) {Inherited: 154 deletions};
\end{scope}
\begin{scope}[shift={(21,0)}]
\fill[pale] (2,2) rectangle (16,10);
\fill[hole] (0,0) rectangle (1,1);
\fill[hole] (1,0) rectangle (2,1);
\fill[hole] (0,1) rectangle (1,2);
\draw[ink] (2,0)--(3,0) (3,0)--(4,0) (4,0)--(5,0) (5,0)--(6,0) (6,0)--(7,0) (7,0)--(8,0) (8,0)--(9,0) (9,0)--(10,0) (10,0)--(11,0) (11,0)--(12,0) (12,0)--(13,0) (13,0)--(14,0) (14,0)--(15,0) (15,0)--(16,0) (16,0)--(17,0) (17,0)--(18,0) (0,1)--(1,1) (1,1)--(2,1) (3,1)--(4,1) (4,1)--(5,1) (7,1)--(8,1) (9,1)--(10,1) (10,1)--(11,1) (13,1)--(14,1) (15,1)--(16,1) (16,1)--(17,1) (0,2)--(1,2) (2,2)--(3,2) (4,2)--(5,2) (5,2)--(6,2) (6,2)--(7,2) (8,2)--(9,2) (10,2)--(11,2) (11,2)--(12,2) (12,2)--(13,2) (14,2)--(15,2) (16,2)--(17,2) (17,2)--(18,2) (1,3)--(2,3) (2,3)--(3,3) (3,3)--(4,3) (4,3)--(5,3) (7,3)--(8,3) (8,3)--(9,3) (9,3)--(10,3) (10,3)--(11,3) (13,3)--(14,3) (14,3)--(15,3) (15,3)--(16,3) (16,3)--(17,3) (0,4)--(1,4) (1,4)--(2,4) (3,4)--(4,4) (5,4)--(6,4) (6,4)--(7,4) (7,4)--(8,4) (9,4)--(10,4) (11,4)--(12,4) (12,4)--(13,4) (13,4)--(14,4) (15,4)--(16,4) (17,4)--(18,4) (1,5)--(2,5) (2,5)--(3,5) (4,5)--(5,5) (6,5)--(7,5) (7,5)--(8,5) (8,5)--(9,5) (10,5)--(11,5) (12,5)--(13,5) (13,5)--(14,5) (14,5)--(15,5) (16,5)--(17,5) (0,6)--(1,6) (1,6)--(2,6) (2,6)--(3,6) (3,6)--(4,6) (5,6)--(6,6) (6,6)--(7,6) (8,6)--(9,6) (9,6)--(10,6) (11,6)--(12,6) (12,6)--(13,6) (14,6)--(15,6) (15,6)--(16,6) (16,6)--(17,6) (17,6)--(18,6) (1,7)--(2,7) (3,7)--(4,7) (4,7)--(5,7) (5,7)--(6,7) (7,7)--(8,7) (9,7)--(10,7) (10,7)--(11,7) (11,7)--(12,7) (13,7)--(14,7) (15,7)--(16,7) (16,7)--(17,7) (0,8)--(1,8) (2,8)--(3,8) (4,8)--(5,8) (5,8)--(6,8) (6,8)--(7,8) (8,8)--(9,8) (10,8)--(11,8) (11,8)--(12,8) (12,8)--(13,8) (14,8)--(15,8) (16,8)--(17,8) (17,8)--(18,8) (1,9)--(2,9) (2,9)--(3,9) (3,9)--(4,9) (4,9)--(5,9) (7,9)--(8,9) (8,9)--(9,9) (9,9)--(10,9) (10,9)--(11,9) (13,9)--(14,9) (14,9)--(15,9) (15,9)--(16,9) (16,9)--(17,9) (0,10)--(1,10) (1,10)--(2,10) (3,10)--(4,10) (5,10)--(6,10) (6,10)--(7,10) (7,10)--(8,10) (9,10)--(10,10) (11,10)--(12,10) (12,10)--(13,10) (13,10)--(14,10) (15,10)--(16,10) (17,10)--(18,10) (1,11)--(2,11) (2,11)--(3,11) (4,11)--(5,11) (7,11)--(8,11) (8,11)--(9,11) (10,11)--(11,11) (13,11)--(14,11) (14,11)--(15,11) (16,11)--(17,11) (0,12)--(1,12) (1,12)--(2,12) (2,12)--(3,12) (3,12)--(4,12) (4,12)--(5,12) (5,12)--(6,12) (6,12)--(7,12) (7,12)--(8,12) (8,12)--(9,12) (9,12)--(10,12) (10,12)--(11,12) (11,12)--(12,12) (12,12)--(13,12) (13,12)--(14,12) (14,12)--(15,12) (15,12)--(16,12) (16,12)--(17,12) (17,12)--(18,12) (0,0)--(0,1) (0,2)--(0,3) (0,3)--(0,4) (0,4)--(0,5) (0,5)--(0,6) (0,6)--(0,7) (0,7)--(0,8) (0,8)--(0,9) (0,9)--(0,10) (0,10)--(0,11) (0,11)--(0,12) (1,0)--(1,1) (1,1)--(1,2) (1,2)--(1,3) (1,4)--(1,5) (1,7)--(1,8) (1,8)--(1,9) (1,10)--(1,11) (2,0)--(2,1) (2,1)--(2,2) (2,3)--(2,4) (2,5)--(2,6) (2,6)--(2,7) (2,7)--(2,8) (2,9)--(2,10) (2,11)--(2,12) (3,1)--(3,2) (3,2)--(3,3) (3,3)--(3,4) (3,4)--(3,5) (3,7)--(3,8) (3,8)--(3,9) (3,9)--(3,10) (3,10)--(3,11) (4,0)--(4,1) (4,2)--(4,3) (4,4)--(4,5) (4,5)--(4,6) (4,6)--(4,7) (4,8)--(4,9) (4,10)--(4,11) (4,11)--(4,12) (5,1)--(5,2) (5,3)--(5,4) (5,4)--(5,5) (5,5)--(5,6) (5,7)--(5,8) (5,9)--(5,10) (5,10)--(5,11) (6,0)--(6,1) (6,1)--(6,2) (6,2)--(6,3) (6,3)--(6,4) (6,5)--(6,6) (6,6)--(6,7) (6,8)--(6,9) (6,9)--(6,10) (6,10)--(6,11) (6,11)--(6,12) (7,1)--(7,2) (7,2)--(7,3) (7,4)--(7,5) (7,6)--(7,7) (7,7)--(7,8) (7,8)--(7,9) (7,10)--(7,11) (8,0)--(8,1) (8,1)--(8,2) (8,3)--(8,4) (8,5)--(8,6) (8,6)--(8,7) (8,7)--(8,8) (8,9)--(8,10) (8,11)--(8,12) (9,1)--(9,2) (9,2)--(9,3) (9,3)--(9,4) (9,4)--(9,5) (9,7)--(9,8) (9,8)--(9,9) (9,9)--(9,10) (9,10)--(9,11) (10,0)--(10,1) (10,2)--(10,3) (10,4)--(10,5) (10,5)--(10,6) (10,6)--(10,7) (10,8)--(10,9) (10,10)--(10,11) (10,11)--(10,12) (11,1)--(11,2) (11,3)--(11,4) (11,4)--(11,5) (11,5)--(11,6) (11,7)--(11,8) (11,9)--(11,10) (11,10)--(11,11) (12,0)--(12,1) (12,1)--(12,2) (12,2)--(12,3) (12,3)--(12,4) (12,5)--(12,6) (12,6)--(12,7) (12,8)--(12,9) (12,9)--(12,10) (12,10)--(12,11) (12,11)--(12,12) (13,1)--(13,2) (13,2)--(13,3) (13,4)--(13,5) (13,6)--(13,7) (13,7)--(13,8) (13,8)--(13,9) (13,10)--(13,11) (14,0)--(14,1) (14,1)--(14,2) (14,3)--(14,4) (14,5)--(14,6) (14,6)--(14,7) (14,7)--(14,8) (14,9)--(14,10) (14,11)--(14,12) (15,1)--(15,2) (15,2)--(15,3) (15,3)--(15,4) (15,4)--(15,5) (15,7)--(15,8) (15,8)--(15,9) (15,9)--(15,10) (15,10)--(15,11) (16,0)--(16,1) (16,2)--(16,3) (16,4)--(16,5) (16,5)--(16,6) (16,6)--(16,7) (16,8)--(16,9) (16,10)--(16,11) (16,11)--(16,12) (17,1)--(17,2) (17,3)--(17,4) (17,4)--(17,5) (17,7)--(17,8) (17,9)--(17,10) (17,10)--(17,11) (18,0)--(18,1) (18,1)--(18,2) (18,2)--(18,3) (18,3)--(18,4) (18,4)--(18,5) (18,5)--(18,6) (18,6)--(18,7) (18,7)--(18,8) (18,8)--(18,9) (18,9)--(18,10) (18,10)--(18,11) (18,11)--(18,12) ;
\draw[teal,dashed,line width=.6pt] (2,2) rectangle (16,10);
\node[font=\small,anchor=north] at (9.0,12.5) {Repaired: 145 deletions};
\end{scope}
\end{tikzpicture}
\caption{Actual inherited and repaired $18\times12$ configurations, reconstructed from the common bulk and its first repair certificate. Dark segments are retained edges. The dashed outline marks the protected core; gold cells in the repaired board are boundary singletons.}
\label{fig:repair}
\end{figure}

\Needspace{7\baselineskip}
\begin{lemma}[Preservation of the core]\label{lem:core}
For a two-dimensional family as in Proposition~\ref{prop:propagate}, let $b_x=w-a_x-6$ and $b_y=t-a_y-6$. Suppose $\min(a_x,b_x,a_y,b_y)\ge b$, the base is a repair of a given periodic bulk phase, and its two-period prototype, with the same phase, preserves every bulk tile meeting its enlarged core. Then every independent expansion preserves all bulk tiles meeting its enlarged core.
\end{lemma}
\begin{proof}
In the locality matching of Lemma~\ref{lem:local}, phase modulo six is preserved in both coordinates. The matches preserve membership in the core as well: fixed-margin positions keep their distance from the relevant outside boundary, while each repeated coordinate lies in its protected interval by the margin inequalities. A bulk tile meeting the core is contained in a $3\times3$ local neighbourhood of a core cell. A failure of its preservation would therefore occur in a matched neighbourhood of the prototype, with the same phase and core incidences. This contradicts the prototype check.
\end{proof}

Appendix~\ref{app:large} gives the twenty-one matrices and their phases, widths and repeat starts. All of them have $b\le6$. Each base and its two-period prototype has been checked for tiling, cost, run and complementary-pair conditions and preservation of the core. The corresponding matrices in the consolidated and earlier single-bulk archives agree exactly. Proposition~\ref{prop:propagate} and Lemma~\ref{lem:core} therefore give an optimal repair throughout each family.

Every unordered residue pair occurs exactly once. Every starting side is at most 23. A side of length at least 18 in a prescribed residue class cannot be smaller than its starting side, for otherwise it would be at most $23-6=17$. Consequently, independent repetition, followed by transposition if necessary, covers every $m,n\ge18$. This proves Theorem~\ref{thm:bulk} and Theorem~\ref{thm:main} in that region.

The area proportion of the protected core is
\[
 \frac{(m-2b)(n-2b)}{mn}\longrightarrow1\qquad\text{as }\min(m,n)\to\infty,
\]
since $b\le6$. Thus the prescribed common bulk can be kept on a proportion tending to one while attaining the exact minimum. No assertion about all optimal constructions, all phases, or a minimal repair width is made.

\subsection{Computational discovery of the repair families}
The next stage required the repeat bands during the search, rather than discovering them after obtaining finite repairs. Eighteen of the twenty-one unordered residue pairs were covered. The remaining pairs $(0,2)$, $(1,3)$ and $(2,2)$ were subsequently resolved using a Boolean encoding of tile placements, periodic identification, and the local exclusions. For $(1,3)$ both dimensions are odd and the budget is three singletons. Every side must meet a singleton by Lemma~\ref{lem:odd}, so at least one singleton must occupy a corner. This does not require an odd number of singletons on each side. The successful $19\times21$ certificate has three singletons and a repair band of width five. These search outcomes are recorded as chronology, not as impossibility results for earlier failed searches.

\section{The remaining geometric strips}\label{sec:strips}
It remains to treat the infinite strips not covered by the large-board theorem. Transpose the board so that $n=h$ is its shorter side and $m=\ell$ the longer. For each height $h=7,\ldots,17$, the six horizontal repeat families in Appendix~\ref{app:strips} begin at the six consecutive lengths
\[
 \max(h,12),\ \max(h,12)+1,\ldots,\max(h,12)+5.
\]
Their base matrices and two-period prototypes satisfy Lemma~\ref{lem:strip} and have the singleton count~\eqref{eq:budget}. All repeat margins are positive, and no singleton occurs within a repeated column. Proposition~\ref{prop:propagate} consequently gives $S(\ell,h)=\LB$ for each such family.

The uncovered positive lengths $\ell\ge h$ are exactly those with $7\le h\le\ell\le11$. There are fifteen of these boards, supplied in Appendix~\ref{app:finite}. They too satisfy Lemma~\ref{lem:strip} and attain the lower bound. This proves Theorem~\ref{thm:main} for all $7\le h\le17$.

\subsection{Computational discovery of the strip families}
The first construction search considered heights six through seventeen under the more restrictive two-dimensional criterion, obtaining 64 of 72 height/residue families. All six height-six cases and one case each at heights seven and eight were unresolved. A subsequent search under the fixed-height criterion supplied both missing families. The $14\times8$ witness uses repeat start $a_x=2$ rather than $4$ and also satisfies the stronger criterion; only the $17\times7$ family fails the stronger vertical run test. Height six was settled instead by the exact transfer method below. The earlier failed searches do not rule out six-period geometric certificates at height six.

\section{Exact column transfer}\label{sec:transfer}
A construction in the L-tromino/singleton class gives an upper bound. To rule out cheaper arbitrary edge deletions, we use an unrestricted column transfer. For a fixed height $h$ the state space is finite and independent of the length.

\subsection{State and recurrence}
Number the $h+1$ horizontal grid lines $0,\ldots,h$. Let $\mathcal P_h=\{(a,b):0\le a<b\le h\}$. At column $x$, after processing all edges up to and including that vertical grid line, a state $Q\subseteq\mathcal P_h$ records precisely the following pairs: there exists a column $j\le x$ at which the entire vertical interval from line $a$ to line $b$ is retained, and both horizontal intervals on lines $a,b$ between columns $j$ and $x$ are retained. For $j=x$ the horizontal condition is vacuous. A pair in $Q$ is therefore an open possibility for completing a rectangle at a later column.

For a retained subset $v\subseteq\{0,\ldots,h-1\}$ of the $h$ edges of a vertical line, define
\[
 V(v)=\{(a,b):\{a,a+1,\ldots,b-1\}\subseteq v\}.
\]
For a retained subset $u\subseteq\{0,\ldots,h\}$ of the $h+1$ horizontal edges of the next unit-wide column, let
\[
 H(u)=\{(a,b):a,b\in u\}.
\]
Write $F_x(Q)$ for the minimum deletion cost among partial configurations with no surviving rectangle and with state $Q$, using $+\infty$ for unreachable states. At length zero there are only the $h$ vertical edges, so
\[
 F_0(Q)=\min_{v:V(v)=Q}(h-|v|),
\]
with the minimum of an empty set interpreted as infinity. Given a current state $Q$, choose $u$ and then the next vertical subset $v$. Put $R=Q\cap H(u)$. The choice is admissible precisely when $R\cap V(v)=\varnothing$. The successor is $R\cup V(v)$, and the increment in deletion cost is $(h+1-|u|)+(h-|v|)$. Thus the update is
\begin{equation}\label{eq:transfer}
 F_{x+1}(Q')=\min_{\substack{Q,u,v:\ R=Q\cap H(u),\ R\cap V(v)=\varnothing,\\ Q'=R\cup V(v)}}
 \bigl(F_x(Q)+2h+1-|u|-|v|\bigr).
\end{equation}
The minimum ranges over all retained subsets of the corresponding edges, including the empty subsets.

\Needspace{11\baselineskip}
\begin{center}
\begin{minipage}{\linewidth}\centering
\begin{tikzpicture}[x=10mm,y=-8mm]
\draw[black!22] (0,0) grid (4,3);
\draw[ink,very thick] (0,1)--(3,1) (0,3)--(3,3) (0,1)--(0,3);
\draw[teal,very thick] (3,1)--(4,1) (3,3)--(4,3);
\draw[hole!75!black,very thick] (4,1)--(4,3);
\node[above,font=\small] at (0,0){$j$};
\node[above,font=\small] at (3,0){$x$};
\node[above,font=\small] at (4,0){$x+1$};
\node[left,font=\small] at (0,1){$a$};\node[left,font=\small] at (0,3){$b$};
\node[anchor=west,align=left,font=\small] at (5,1.8) {$(a,b)\in Q\cap H(u)$\\and $(a,b)\in V(v)$:\\reject the closure.};
\end{tikzpicture}
\par\smallskip\small A retained left side is remembered only while both corresponding horizontal runs survive. A matching right side closes a rectangle and is forbidden.
\end{minipage}
\end{center}

\Needspace{7\baselineskip}
\begin{proposition}[Exactness of the transfer]\label{prop:transfer}
For each $h\ge1$ and $\ell\ge1$, $S(\ell,h)=\min_Q F_\ell(Q)$.
\end{proposition}
\begin{proof}
At length zero the state has the stated meaning. Assume the state description is exact at column $x$. A left side in an earlier column remains a candidate at $x+1$ exactly if the two newly added horizontal edges are retained, giving $R$. A previously absent rectangle can become complete only with its right side at the new column. This occurs exactly when a pair in $R$ is also in $V(v)$. For an admissible choice, previously open sides persist through $R$, while newly retained vertical sides supply $V(v)$. Thus the successor state again has exactly the stated meaning. The update rejects precisely the configurations completing a rectangle at the new column. Every edge is chosen and charged once, and future admissibility and cost increments depend only on the current state. Taking the minimum over all choices therefore enumerates all rectangle-eliminating configurations and computes their least cost.
\end{proof}

\subsection{A full-vector certificate of an infinite recurrence}
For fixed $h$ let $f_x=\min_Q F_x(Q)$ and $\widehat F_x=F_x-f_x$, keeping infinity entries infinite. The transition in~\eqref{eq:transfer} commutes with adding a common constant to every finite entry. This yields a simple finite-to-infinite certificate.
\Needspace{7\baselineskip}
\begin{lemma}[Additive repetition]\label{lem:repeat}
If $\widehat F_a=\widehat F_b$ as full state vectors for $0\le a<b$, including the same finite support, and $g=f_b-f_a$, then
\[
 F_{b+t}=F_{a+t}+g\quad(t\ge0),\qquad f_{x+b-a}=f_x+g\quad(x\ge a).
\]
\end{lemma}
\begin{proof}
The initial equality is $F_b=F_a+g$. Applying the fixed transfer once preserves it, and induction gives the equality for every subsequent step. Taking minima yields the scalar recurrence.
\end{proof}
This is stronger than a repetition of scalar minima, which by itself would not prove any subsequent equality. In the implementation, pairs in $\mathcal P_h$ are indexed in lexicographic order, and subsets are represented by bit masks. The full vector has $2^{\binom{h+1}{2}}$ positions. The verifier enumerates the reachable positions, then compares normalized finite entries and their masks exactly. Its intermediate minimization over $R=Q\cap H(u)$ is simply a factorization of~\eqref{eq:transfer}, since admissibility of the next vertical subset depends on $R$ alone.

\Needspace{14\baselineskip}
\subsection{Finite transfer certificates}
The following full-vector repetitions were verified by the supplied C++17 program. The sparse Python program independently reproduces the first five heights. The twelve endpoint vectors are also supplied as canonical text files in \texttt{transfer\_vectors/}, with SHA-256 fingerprints and a documented pair-index convention. The runner recomputes them and compares every finite mask and normalized cost; the original exact full-vector comparison is retained.
\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
$h$&$a$&$b$&$b-a$&$g$&Finite support at repetition\\\midrule
1&0&1&1&1&2\\
2&1&3&2&3&8\\
3&4&5&1&2&54\\
4&9&20&11&30&522\\
5&11&14&3&10&6388\\
6&8&10&2&8&90620\\\bottomrule
\end{tabular}
\end{center}
For each height the complete initial scalar list through $b$ is recorded in Appendix~\ref{app:transfer}. The auxiliary initialization $\ell=0$ has cost zero. For $\ell\ge h$, the corresponding expressions are those in~\eqref{eq:main}; at heights five and six these reduce to
\[
 S(\ell,5)=1+\lfloor10\ell/3\rfloor+\ind_{\{\ell\equiv2\pmod3\}},\qquad
 S(\ell,6)=4\ell+1.
\]
For smaller positive lengths symmetry gives the values listed in the appendix. Each arithmetic expression (with those initial exceptions) satisfies its displayed additive recurrence beyond $a$: the periods are respectively $1,2,1,11,3,2$ with increments $1,3,2,30,10,8$. Lemma~\ref{lem:repeat}, the verified initial values, and these arithmetic recurrences prove the six narrow-height evaluations for every length. The finite formula-period tests in the programs are supplementary to this elementary arithmetic verification. In particular the formula for height four is not inferred by fitting a period to a list of computed optima.

\section{Completion and consequences}\label{sec:completion}
The lower bound of Proposition~\ref{prop:lower} holds for arbitrary deletions whenever both dimensions are at least two. Section~\ref{sec:repair} attains it for $h\ge18$, and Section~\ref{sec:strips} attains it for $7\le h\le17$. Section~\ref{sec:transfer} evaluates the unrestricted optimum for every $h\le6$, agreeing with the lower bound for heights five and six. These ranges exhaust all positive pairs, so Theorem~\ref{thm:main} follows. The large-board construction also establishes Theorem~\ref{thm:bulk}.

\begin{center}\small
\begin{tabular}{lll}\toprule
Shorter side&Certificate mechanism&Finite input\\\midrule
1--6&Exact column transfer&6 full-vector repetitions\\
7--17&One-directional periodic construction&66 families + 15 boards\\
$\ge18$&Independent two-directional expansion&21 families\\\bottomrule
\end{tabular}
\end{center}
\subsection{The height-four exception}
In the height-four strip,
\[
 S(4,\ell+11)=S(4,\ell)+30,\qquad \ell\ge4.
\]
In fact, the ceiling formula is valid for $\ell\ge2$; the transfer certifies it through $20$ and propagates it from $9$ onwards. Since
\[
 S(4,\ell)-\frac{8\ell}{3}=\frac{2\ell}{33}+\left(\left\lceil\frac{30\ell}{11}\right\rceil-\frac{30\ell}{11}\right),
\]
its excess above the area term tends to infinity as the length increases, in contrast to the bounded correction for every fixed height at least five. Heights one and two likewise have different leading densities. Height three already agrees with the area law. The recurrence for height four is established here by a full-state certificate. A separate construction and lower-bound certificate obtained during review are given in Section~\ref{sec:heightfour}; a purely geometric necessity proof remains open in this work.

\subsection{Return to the diagonal}
On the diagonal, the area is $n^2$ and $\varepsilon(n,n)=\ind_{\{\gcd(n,6)=1\}}$ for $n\ge2$. The first four square values obtained from~\eqref{eq:main} are $1,3,7,11$. For $n\ge5$ the expression reduces to~\eqref{eq:square}. Thus the rectangular evaluation agrees with the square result at every order, and the two-directional increments~\eqref{eq:increments} now hold throughout $m,n\ge5$ by the exact formula.

\subsection{Scope of the construction calculus}
The restriction of a solved host preserves feasibility; gluing along intact seams adds defects; six-period extension preserves a certified defect; translation of an observation window changes the exposed boundary; and fixed-width repair can recover optimality for a suitable phase in the large-board region. Column transfer has a different role: it evaluates the unrestricted optimum without assuming a particular tiling structure. The original proof does not classify all optimum deletion sets. The existence of an optimal tiling at every size is established separately below. Nor does the present work solve the variable-length deletion problem, in which a single operation may remove more than one unit edge.

\section{Universal optimal-tiling existence}\label{sec:optimaltiling}
The following argument establishes a further property of the unrestricted minimum in Theorem~\ref{thm:main}: its value can always be realized by the two kinds of pieces.

\begin{proof}[Proof of Theorem~\ref{thm:optimaltiling}]
For shorter side at least seven, Sections~\ref{sec:repair} and \ref{sec:strips} already supply such constructions. It remains to show the assertion at heights $1\le h\le6$. Every such partition with $e$ singletons costs $(2h\ell+e)/3$. Thus it suffices to attain the singleton budget $e=3S(h,\ell)-2h\ell$.

Use columns numbered from zero and horizontal levels $0,\dots,h$. At a partially filled board after $x$ nonfinal columns, a state consists of $(O,J,Q)$: occupied cells in the next column due to Ls started earlier; the horizontal edges there already forced deleted by those Ls; and the open-pair mask of the unrestricted transfer of Section~\ref{sec:transfer}. The latter records the pairs of levels with an available retained earlier vertical side and two surviving horizontal runs. Each L spans exactly two adjacent columns. Hence $O,J$ contain all unfinished geometric obligations.

For a current column, fill the first unoccupied cell by an eligible boundary singleton or by one of the four three-cell subsets of a $2\times2$ block spanning the current and next columns. Require disjoint occupancy. A singleton is permitted only on the exterior, and its deletion follows the opening priority. A tile started in this column records its cells and forced deletions in the next column. At the first column the open mask $Q$ is initialized to the retained intervals of the actual left vertical boundary, after its openings are chosen; in the final column new Ls are forbidden and east-side openings are allowed. Width one is simultaneously first and final.

The union of the pending and newly assigned horizontal deletions determines the mask $H(u)$ of pairs with both horizontal edges retained. The crossing Ls and singleton openings determine the mask $V(v)$ of retained vertical intervals on the next vertical line. As in~\eqref{eq:transfer}, put $R=Q\cap H(u)$ and reject the choice exactly when $R\cap V(v)\ne\varnothing$. The new mask is $R\cup V(v)$. This tests all newly closed rectangles. Keep the minimum number of singletons for each successor triple. At completion no occupied or forced-cut masks remain pending.

The enumeration is exhaustive: in any partition the first free cell is either a singleton or belongs to an L whose leftmost column is the current one; every such L occurs in the stated four choices at an appropriate pair of adjacent rows. Conversely, every accepted path produces a valid partition and no surviving rectangle. Future feasibility and cost depend only on the triple, so retaining the least cost is exact.

Let $M_x$ be the unfinished cost vector, with unreachable triples assigned infinity. The initial state before the first column is $(0,0,0)$ of cost zero; the first-column rule initializes the actual left boundary. For $x\ge1$ the nonfinal transfer is fixed; finishing uses a fixed final transfer. Both commute with adding a constant to finite entries. Equality $M_b=M_a+g$, with identical finite support, therefore gives an additive recurrence of gain $g$ and period $b-a$ for the finished optimum from width $a+1$ onward. The first column is treated separately.
\begin{center}\small
\begin{tabular}{rrrrrr}\toprule
$h$&$a$&$b$&$g$&Support&First width\\\midrule
1&1&2&1&1&2\\
2&2&4&1&5&3\\
3&2&3&0&15&3\\
4&7&18&2&67&8\\
5&5&8&0&205&6\\
6&7&9&0&762&8\\\bottomrule
\end{tabular} \enlargethispage{\baselineskip}
\end{center}
The reconstructed verifier checks the complete normalized vectors at these endpoints and every finished width from 1 through $b+1$ for each height: fifty finished minima in total. The finite ledger is in Appendix~\ref{app:tiling}; the twelve complete endpoint vectors, including their minima and ordered finite support, are in the companion files. For $\ell\ge h$ the required budgets are
\[
\begin{array}{c|l}
h&3S(h,\ell)-2h\ell\\\hline
1&\ell\\
2&3\lceil3\ell/2\rceil-4\ell\\
3&3\\
4&3\lceil30\ell/11\rceil-8\ell\\
5&3,\ 2,\ 4\quad(\ell\equiv0,1,2\pmod3,\text{ respectively})\\
6&3
\end{array}
\]
The displayed elementary formulas have exactly the gains above over the corresponding periods, beginning at the indicated widths. The checked initial values and full-vector repetitions consequently establish the desired budget for all widths. Transposition preserves feasibility; if the priority rule changes a corner opening, either exterior edge of that corner cell breaks every rectangle containing it, so the opening may be reselected without changing cost. The statement follows.
\end{proof}

For a rectangle-eliminating partition of the stated form, let $e$ be its number of boundary singletons, and let $e_{\min}(m,n)$ denote the least such number among all valid partitions of that form. Theorem~\ref{thm:optimaltiling} makes this minimum finite at every positive size and gives
\begin{equation}\label{eq:tilingequiv}
 \boxed{S(m,n)=\frac{2mn+e_{\min}(m,n)}3,\qquad e_{\min}(m,n)=3S(m,n)-2mn.}
\end{equation}
In the defect identity~\eqref{eq:defect}, some optimum always has $\sigma=\beta=0$ and $E=e_{\min}(m,n)$. The unrestricted optimization and the restricted geometric optimization agree in value; it is not asserted that all minimizers have the indicated component structure.

\section{Height four: eleven columns for thirty deletions}\label{sec:heightfour}
A separate argument for the exceptional strip combines the intact-seam gluing operation of Section~\ref{sec:calculus} with a finite lower-bound certificate on the unrestricted transfer graph. This alternative argument is not needed for Theorem~\ref{thm:main}, but its upper-bound construction makes the additive period explicit geometrically.

\subsection{Five gluing blocks}
The five matrices in Appendix~\ref{app:heightfour} have widths $2,3,4,5,11$ and height four. Each is verified by reconstruction of its tile partition and direct tests of every rectangular perimeter. Each right boundary is fully retained; for widths four and eleven both vertical boundaries are retained. The width-eleven block consists of fourteen L-trominoes and two opened boundary singletons, at cost thirty. Figure~\ref{fig:elevenblock} displays its retained edges and singleton cells.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=10mm,y=-10mm]
\fill[tileA] (0,0) rectangle ++(1,1);
\fill[tileA] (1,0) rectangle ++(1,1);
\fill[tileA] (0,1) rectangle ++(1,1);
\fill[pale] (3,0) rectangle ++(1,1);
\fill[pale] (3,1) rectangle ++(1,1);
\fill[pale] (2,0) rectangle ++(1,1);
\fill[tileB] (5,0) rectangle ++(1,1);
\fill[tileB] (6,0) rectangle ++(1,1);
\fill[tileB] (5,1) rectangle ++(1,1);
\fill[tileA] (8,0) rectangle ++(1,1);
\fill[tileA] (8,1) rectangle ++(1,1);
\fill[tileA] (7,0) rectangle ++(1,1);
\fill[pale] (10,0) rectangle ++(1,1);
\fill[pale] (10,1) rectangle ++(1,1);
\fill[pale] (9,0) rectangle ++(1,1);
\fill[tileB] (1,1) rectangle ++(1,1);
\fill[tileB] (2,1) rectangle ++(1,1);
\fill[tileB] (1,2) rectangle ++(1,1);
\fill[tileA] (6,1) rectangle ++(1,1);
\fill[tileA] (7,1) rectangle ++(1,1);
\fill[tileA] (6,2) rectangle ++(1,1);
\fill[pale] (4,2) rectangle ++(1,1);
\fill[pale] (3,2) rectangle ++(1,1);
\fill[pale] (4,1) rectangle ++(1,1);
\fill[tileB] (9,2) rectangle ++(1,1);
\fill[tileB] (8,2) rectangle ++(1,1);
\fill[tileB] (9,1) rectangle ++(1,1);
\fill[tileA] (0,3) rectangle ++(1,1);
\fill[tileA] (0,2) rectangle ++(1,1);
\fill[tileA] (1,3) rectangle ++(1,1);
\fill[pale] (2,3) rectangle ++(1,1);
\fill[pale] (2,2) rectangle ++(1,1);
\fill[pale] (3,3) rectangle ++(1,1);
\fill[tileB] (5,3) rectangle ++(1,1);
\fill[tileB] (4,3) rectangle ++(1,1);
\fill[tileB] (5,2) rectangle ++(1,1);
\fill[tileA] (7,3) rectangle ++(1,1);
\fill[tileA] (7,2) rectangle ++(1,1);
\fill[tileA] (8,3) rectangle ++(1,1);
\fill[pale] (10,3) rectangle ++(1,1);
\fill[pale] (9,3) rectangle ++(1,1);
\fill[pale] (10,2) rectangle ++(1,1);
\fill[hole] (4,0) rectangle ++(1,1);\node[font=\small] at (4.5,0.5){$o$};
\fill[hole] (6,3) rectangle ++(1,1);\node[font=\small] at (6.5,3.5){$o$};
\draw[ink,line width=.7pt] (0,0)--(1,0);
\draw[ink,line width=.7pt] (1,0)--(2,0);
\draw[ink,line width=.7pt] (2,0)--(3,0);
\draw[ink,line width=.7pt] (3,0)--(4,0);
\draw[ink,line width=.7pt] (5,0)--(6,0);
\draw[ink,line width=.7pt] (6,0)--(7,0);
\draw[ink,line width=.7pt] (7,0)--(8,0);
\draw[ink,line width=.7pt] (8,0)--(9,0);
\draw[ink,line width=.7pt] (9,0)--(10,0);
\draw[ink,line width=.7pt] (10,0)--(11,0);
\draw[ink,line width=.7pt] (1,1)--(2,1);
\draw[ink,line width=.7pt] (2,1)--(3,1);
\draw[ink,line width=.7pt] (4,1)--(5,1);
\draw[ink,line width=.7pt] (6,1)--(7,1);
\draw[ink,line width=.7pt] (7,1)--(8,1);
\draw[ink,line width=.7pt] (9,1)--(10,1);
\draw[ink,line width=.7pt] (0,2)--(1,2);
\draw[ink,line width=.7pt] (2,2)--(3,2);
\draw[ink,line width=.7pt] (3,2)--(4,2);
\draw[ink,line width=.7pt] (5,2)--(6,2);
\draw[ink,line width=.7pt] (7,2)--(8,2);
\draw[ink,line width=.7pt] (8,2)--(9,2);
\draw[ink,line width=.7pt] (10,2)--(11,2);
\draw[ink,line width=.7pt] (1,3)--(2,3);
\draw[ink,line width=.7pt] (3,3)--(4,3);
\draw[ink,line width=.7pt] (4,3)--(5,3);
\draw[ink,line width=.7pt] (6,3)--(7,3);
\draw[ink,line width=.7pt] (8,3)--(9,3);
\draw[ink,line width=.7pt] (9,3)--(10,3);
\draw[ink,line width=.7pt] (0,4)--(1,4);
\draw[ink,line width=.7pt] (1,4)--(2,4);
\draw[ink,line width=.7pt] (2,4)--(3,4);
\draw[ink,line width=.7pt] (3,4)--(4,4);
\draw[ink,line width=.7pt] (4,4)--(5,4);
\draw[ink,line width=.7pt] (5,4)--(6,4);
\draw[ink,line width=.7pt] (7,4)--(8,4);
\draw[ink,line width=.7pt] (8,4)--(9,4);
\draw[ink,line width=.7pt] (9,4)--(10,4);
\draw[ink,line width=.7pt] (10,4)--(11,4);
\draw[teal,very thick] (0,0)--(0,1);
\draw[ink,line width=.7pt] (2,0)--(2,1);
\draw[ink,line width=.7pt] (4,0)--(4,1);
\draw[ink,line width=.7pt] (5,0)--(5,1);
\draw[ink,line width=.7pt] (7,0)--(7,1);
\draw[ink,line width=.7pt] (9,0)--(9,1);
\draw[teal,very thick] (11,0)--(11,1);
\draw[teal,very thick] (0,1)--(0,2);
\draw[ink,line width=.7pt] (1,1)--(1,2);
\draw[ink,line width=.7pt] (3,1)--(3,2);
\draw[ink,line width=.7pt] (4,1)--(4,2);
\draw[ink,line width=.7pt] (5,1)--(5,2);
\draw[ink,line width=.7pt] (6,1)--(6,2);
\draw[ink,line width=.7pt] (8,1)--(8,2);
\draw[ink,line width=.7pt] (9,1)--(9,2);
\draw[ink,line width=.7pt] (10,1)--(10,2);
\draw[teal,very thick] (11,1)--(11,2);
\draw[teal,very thick] (0,2)--(0,3);
\draw[ink,line width=.7pt] (1,2)--(1,3);
\draw[ink,line width=.7pt] (2,2)--(2,3);
\draw[ink,line width=.7pt] (3,2)--(3,3);
\draw[ink,line width=.7pt] (5,2)--(5,3);
\draw[ink,line width=.7pt] (6,2)--(6,3);
\draw[ink,line width=.7pt] (7,2)--(7,3);
\draw[ink,line width=.7pt] (8,2)--(8,3);
\draw[ink,line width=.7pt] (10,2)--(10,3);
\draw[teal,very thick] (11,2)--(11,3);
\draw[teal,very thick] (0,3)--(0,4);
\draw[ink,line width=.7pt] (2,3)--(2,4);
\draw[ink,line width=.7pt] (4,3)--(4,4);
\draw[ink,line width=.7pt] (6,3)--(6,4);
\draw[ink,line width=.7pt] (7,3)--(7,4);
\draw[ink,line width=.7pt] (9,3)--(9,4);
\draw[teal,very thick] (11,3)--(11,4);
\end{tikzpicture}
\caption{A repeatable $11\times4$ construction. Dark segments are retained edges; the two highlighted singleton cells open to the exterior. Both vertical seams are fully retained (teal). Constructed from the matrix in Appendix~\ref{app:heightfour}.}\label{fig:elevenblock}
\end{figure}

For widths $r=2,\dots,12$ the block-width recipes are
\[
\begin{array}{c|rrrrrr}
r&2&3&4&5&6&7\\\hline
&2&3&4&5&2+4&3+4\\[2pt]
r&8&9&10&11&12&\\\hline
&4+4&5+4&2+4+4&11&4+4+4&
\end{array}
\]
Their costs equal $\lceil30r/11\rceil$. Every $\ell\ge2$ is uniquely $r+11q$ with $2\le r\le12$, $q\ge0$. Appending $q$ width-eleven blocks proves the upper bound $\lceil30\ell/11\rceil$.
\subsection{An integer potential for arbitrary deletions}
Use the unrestricted transfer of Section~\ref{sec:transfer}. There are $2^{\binom52}=1024$ pair masks. Write $s\to t$ for a legal labelled transition, with cost $c$ (number of newly deleted unit edges); an initial vertical-line choice has cost $k$ and state $s_0$. Initialize $P_0(s)=0$ for every mask, then apply eleven simultaneous updates
\[
P_{j+1}(s)=\max\bigl(0,\max_{s\to t}(30-11c+P_j(t))\bigr).
\]
The result $P=P_{11}$ is an explicitly recomputable integer vector, not a claim that eleven iterations must in general give a feasible potential. Its validity is checked separately: the supplied reconstruction checks all 16 initial choices and all 379,665 legal labelled transitions. The full potential vector is also supplied as a canonical text file, and is compared entry by entry with the recomputation. It obtains $0\le P(s)\le30$ and verifies
\[
P(s_0)\le11k,\qquad 11c-30\ge P(t)-P(s).
\]
For any legal path of $\ell$ transitions with total deletion cost $d=k+\sum c$, summing and telescoping gives
\[
11d-30\ell\ge11k+P(s_{\mathrm{final}})-P(s_0)\ge P(s_{\mathrm{final}})\ge0.
\]
Because the unrestricted transfer represents every deletion set with no surviving rectangle, integrality proves the matching ceiling lower bound. The width-one minimum is four by Theorem~\ref{thm:main} (or by the direct one-column check). No geometric assumption is imposed in this lower bound.

The limiting slope is $30/11$. If there is an eventual additive period $p>0$ with integer gain $g$, iteration and the limiting slope imply $g/p=30/11$, so $11\mid p$. The formula itself has period eleven and gain thirty. Thus eleven is the least eventual additive period of the scalar optimum, not merely a period of the particular construction. This is an explicit geometric upper construction and a finite computational lower bound; a purely geometric necessity proof is still open here.

\Needspace{20\baselineskip}
\subsection*{Open questions}
The exact evaluation and existence theorems leave the following questions open within the present investigation.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item \emph{Classification.} Which rectangle-eliminating deletion sets attain $S(m,n)$? In particular, which optima are not of the L-tromino and opened-boundary-singleton form, and which values of $E,\sigma,\beta$ can occur at optimality?
\item \emph{Enumeration.} How many distinct optimal deletion sets exist at each size? How many arise from the tiling construction of Theorem~\ref{thm:optimaltiling}, and how many remain after identifying configurations related by symmetries of the board?
\item \emph{Repair width and threshold.} For the common periodic bulk of Theorem~\ref{thm:bulk}, determine the least sufficient repair width at each size, allowing the stated phase and axis choices. Determine the smallest uniform threshold for the width-six assertion, and the trade-off between threshold and width.
\item \emph{Phase dependence.} Does every translation phase of this same bulk admit an optimal fixed-width repair? If not, characterize the admissible phases and the required widths.
\item \emph{Height four.} Give a purely geometric necessity argument for the rate $30/11$ and the ceiling formula, without exhaustive transfer-state computation or the finite potential certificate.
\item \emph{Variable-length deletion.} Extend the investigation to arbitrary rectangles when each deletion operation may remove a straight segment of at most a prescribed integer length, rather than only one unit edge.
\end{enumerate}
The separate graphical companion \emph{An Atlas of Optimal Constructions} displays the certified bases, their two-period prototypes and the height-four gluing blocks, with both tile and retained-edge views. It is an aid to investigation; the proof-critical inputs remain the explicit matrices and verification procedures of this paper.

\section{Dreyer--Biedl and Niu--Tang Patterns}\label{sec:niu-tang}
We introduce the following terminology.
\begin{definition}[Dreyer--Biedl pattern]\label{def:dreyer-biedl}
A \emph{Dreyer--Biedl pattern} is an optimal L-tromino and opened-boundary-singleton construction on a square grid with either no designated repeat bands or one designated six-cell repeat band per coordinate. In the latter case the fixed margins are identical on both axes and nonempty, neither band contains a singleton, and equal positive integer repetitions of both bands yield optimal constructions of the same type, with cost $a(n)$ at order $n$.
\end{definition}
\begin{definition}[Niu--Tang pattern]\label{def:niu-tang}
A \emph{Niu--Tang pattern} is an optimal L-tromino and opened-boundary-singleton construction on a rectangular grid with both dimensions at least five and at most one designated six-cell repeat band per coordinate. Each band has nonempty fixed margins and contains no singleton. Independent positive integer repetitions of the designated bands yield optimal constructions of the same type, with cost $L(m,n)$ at dimensions $m,n$.
\end{definition}
The six templates and eleven bases in~\cite{square} are Dreyer--Biedl patterns. Appendices~\ref{app:large}--\ref{app:finite} catalogue Niu--Tang patterns with two, one and no repeat directions, respectively.

\section{Reproducibility and provenance}
The construction matrices were found by computer-assisted search in dialogue with \textbf{ChatGPT}. They are explicit finite inputs, and the verification programs do not invoke the search solver. The geometry checker reconstructs the partition and all deleted edges, verifies the relevant local criterion, tests that the singleton counts and expansion margins are correct, and checks the coverage of every residue family and finite gap. Its supplementary direct audit checks 5,862,256 rectangular perimeters across the recorded bases and prototypes, with no survivors. The narrow-height checker verifies the entire cost vectors at the repetition endpoints, rather than only the scalar optima.

The separate single-bulk archive is supplied to retain the additional protected-core property, the eight finite repair experiments and their earlier search records. Its two verification implementations check the same twenty-one large-family matrices used here. The first additionally verifies the core preservation of the repaired boards; the second reconstructs the deletion edges independently. The optional Boolean search source covers the last three large-board residue pairs $(0,2)$, $(1,3)$ and $(2,2)$; it is not required for verification. The printed matrices in this draft are transcriptions of the certificate files; the supplied consistency program compares them character for character and checks their expansion metadata.

Run the complete reproducibility procedure from the extracted source directory:
\begin{verbatim}
python3 verify_all.py
\end{verbatim}
This checks the manifest and JSON format versions, runs the documented verification commands, compares the reference logs and full endpoint vectors, exercises the negative controls, and rebuilds the PDF in a temporary directory for comparison with the distributed manuscript. The README specifies the tested environment and individual commands. All proof-critical computations are finite; the locality and full-vector repetition lemmas supply the infinite steps. Direct perimeter audits and unequal expansions are supplementary checks.

The review-derived arguments in Sections~\ref{sec:optimaltiling}--\ref{sec:heightfour} are verified by two additional standard-library implementations. They reconstruct the restricted transfer, the five gluing blocks and all inequalities for the integer potential; the ordered endpoint vectors and potential are supplied and recomputed by the runner. The original manuscript and data are licensed under CC BY 4.0; the verification and search software is licensed under MIT.

\paragraph{Literature access.} The historical discussion follows the square-grid paper and accessible abstracts, bibliographic records and publisher excerpts. Reid's odd-side argument is explicitly credited. The complete Dreyer--Biedl and Niu--Tang texts have not been compared. No claim of historical priority is made here.

\clearpage
\appendix
\setlength{\parindent}{0pt}
\newcommand{\certhead}[1]{\textbf{\boldmath #1}\par\smallskip}
\newcommand{\certrows}[1]{{\fontsize{9.5}{11.4}\selectfont\ttfamily\begin{tabular}{@{}l@{}}#1\end{tabular}}}
\section{Niu--Tang Patterns: two-dimensional periodic matrices}\label{app:large}
Each entry gives the width $w$, height $t$, zero-based starts $(a_x,a_y)$ of the repeated bands, repair width $b$, and bulk phase $(p_x,p_y)$. Repeat six columns starting at $a_x$ and six rows starting at $a_y$ independently. Vertical bars delimit the six-column word, and horizontal space marks the six-row band. The printed symbols are the base matrix, not its two-period prototype.\par\vspace{8mm}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 0 18 12 6 3
\certhead{$18\times12$ \quad $r,s=(0,0)$}
{\small $a_x=6,\ a_y=3$\par $b=2,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
ooE..S|E.E..S|E.E..S\\
o..E..|...E..|...E..\\
.N...S|.N...S|.N...S\\[2pt]
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\[2pt]
N...S.|N...S.|N...S.\\
..W...|..W...|..W...\\
N..W.W|N..W.W|N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 1 18 19 6 6
\certhead{$18\times19$ \quad $r,s=(0,1)$}
{\small $a_x=6,\ a_y=6$\par $b=5,\ (p_x,p_y)=(5,5)$\par}\smallskip
\certrows{
o.SE.E|.E..SE|.E..So\\
E.....|...S..|..E...\\
.E..N.|N...E.|N....W\\
...N.E|..W..E|..SN..\\
N.N...|E..W..|E....W\\
E...W.|.E..W.|.E.N..\\[2pt]
..N..N|...S.N|...S.W\\
.N..N.|..S.N.|..S..S\\
N..N..|W..E..|W..E..\\
..W..S|.W...S|.W...S\\
N..W..|E.N...|E.N...\\
E...W.|.E..W.|.E..W.\\[2pt]
..N..N|...S.N|...S.W\\
.N..N.|..S.N.|..S..S\\
N..N..|W...S.|W...S.\\
E.N..S|.W.S..|.W.S..\\
.E.E..|..S..W|..S..W\\
......|W.....|W....S\\
N.N.N.|.W.WN.|.W.Wo.\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 2 18 20 6 7
\certhead{$18\times20$ \quad $r,s=(0,2)$}
{\small $a_x=6,\ a_y=7$\par $b=3,\ (p_x,p_y)=(3,5)$\par}\smallskip
\certrows{
E.E..S|E.E..S|E.E..S\\
....S.|....S.|....S.\\
.N...E|.N...E|.N....\\
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\[2pt]
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\[2pt]
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
....S.|W...S.|W...S.\\
oN....|.N....|.N....\\
oo.W.W|N..W.W|N..W.W\\
}
\end{minipage}
\par\vspace{8mm}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 3 18 15 6 4
\certhead{$18\times15$ \quad $r,s=(0,3)$}
{\small $a_x=6,\ a_y=4$\par $b=3,\ (p_x,p_y)=(3,4)$\par}\smallskip
\certrows{
oo.E..|S.SE..|S.SE.o\\
..W..S|.....S|.....S\\
N...S.|.W..S.|.W..S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
....S.|W...S.|W...S.\\
.N....|.N....|.N....\\
N..W.W|N..W.W|N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 4 18 16 6 5
\certhead{$18\times16$ \quad $r,s=(0,4)$}
{\small $a_x=6,\ a_y=5$\par $b=3,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..S|E.E..S|E.E..S\\
...E..|...E..|...E..\\
.N...S|.N...S|.N...S\\
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..o\\
....S.|W...S.|W...N.\\
.N....|.N....|.W.N..\\
N..W.W|N..W.W|o.Wo.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 5 18 17 6 5
\certhead{$18\times17$ \quad $r,s=(0,5)$}
{\small $a_x=6,\ a_y=5$\par $b=3,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..S|E.E..S|E.E..S\\
...E..|...E..|...E..\\
.N...S|.N...S|.N...S\\
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N...S|.N...S|.N...S\\
N...S.|N...S.|N...S.\\
..W..E|..W..E|..W...\\[2pt]
N..W..|.S.W..|.S.W.W\\
E.E.N.|..E.N.|..E..S\\
...E..|W..E..|W..E..\\
.N..E.|.N..E.|.N...S\\
N.....|N.....|N...S.\\
o.WN.N|..WN.N|..Wo.o\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Niu--Tang Patterns: two-dimensional matrices (continued)}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 6 19 19 6 6
\certhead{$19\times19$ \quad $r,s=(1,1)$}
{\small $a_x=6,\ a_y=6$\par $b=5,\ (p_x,p_y)=(3,4)$\par}\smallskip
\certrows{
oE..S.|S.SE..|S.SE..S\\
..E...|.....S|....E..\\
N....W|.W..S.|.W.S..o\\
E..N.E|..W..E|..S..N.\\
..N...|.S.W..|.S..N.o\\
.N..N.|..E.N.|...N..S\\[2pt]
N..N..|W..E..|W.N.E..\\
..W..S|.N...S|.N....S\\
N..W..|N...S.|N..N...\\
E...WE|..W..E|..W..W.\\
..N...|.S.W..|.S.W..W\\
.N..N.|..E.N.|....W.S\\[2pt]
N..N..|W..E..|W.N..S.\\
E.N..S|.N...S|.N..S..\\
.E..S.|N...S.|N..S..W\\
...S..|S.W...|S.S...S\\
N...E.|...WE.|....W..\\
..W...|.W....|.W...W.\\
N..WoN|..WN.N|..WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 7 19 20 6 7
\certhead{$19\times20$ \quad $r,s=(1,2)$}
{\small $a_x=6,\ a_y=7$\par $b=5,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E..SE.|E..SE.|E..So.S\\
.E....|..S...|..S.E..\\
..E..N|...E.N|......S\\
N...N.|.W..E.|.W.N...\\
E..N.E|..W..E|..W..W.\\
..N...|.S.W..|.S.W..W\\
.N..N.|..E.N.|....W.S\\[2pt]
N..N..|W..E..|W.N.E..\\
..W..S|.N...S|.N....S\\
N..W..|N...S.|N..N...\\
E...WE|..W..E|..W..W.\\
..N...|.S.W..|.S.W..W\\
.N..N.|..E.N.|....W.S\\[2pt]
N..N..|W..E..|W.N.E..\\
..W..S|.N...S|.N....S\\
N..W..|N...S.|N..N...\\
E...WE|..W..E|..W..W.\\
..N...|.S.W..|.S.W..W\\
.N..N.|....N.|....N..\\
N.oN..|W.WN..|W.WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 8 19 21 6 7
\certhead{$19\times21$ \quad $r,s=(1,3)$}
{\small $a_x=6,\ a_y=7$\par $b=5,\ (p_x,p_y)=(3,2)$\par}\smallskip
\certrows{
E..S.S|E.E..S|E.E..So\\
.E....|....S.|....S..\\
o...W.|SN....|SN....W\\
E.N..S|...W.S|...W..S\\
..S.S.|.W..S.|.W..W..\\
E....E|..W..E|..W..W.\\
...W..|.S.W..|.S.W..W\\[2pt]
.N..N.|..E.N.|....W.S\\
N..N..|W..E..|W.N.E..\\
..W..S|.N...S|.N....S\\
N..W..|N...S.|N..N...\\
E...WE|..W..E|..W..W.\\
..N...|.S.W..|.S.W..W\\[2pt]
.N..N.|..E.N.|....W.S\\
N..N..|W..E..|W.N.E..\\
E.N..S|.N...S|.N....S\\
.E..S.|N...S.|N..N...\\
...S.E|..W..E|..W..W.\\
N.....|.S.W..|.S.W..W\\
..W.N.|....N.|....N..\\
N..Wo.|W.WN..|W.WN..W\\
}
\end{minipage}
\par\vspace{8mm}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 9 19 22 6 8
\certhead{$19\times22$ \quad $r,s=(1,4)$}
{\small $a_x=6,\ a_y=8$\par $b=4,\ (p_x,p_y)=(5,3)$\par}\smallskip
\certrows{
E..SE.|E..SE.|E.oE.E.\\
.E....|.E....|.E....o\\
...S.N|...S.N|...SN..\\
N...N.|..S.N.|..S...W\\
..WE..|W..E..|W...N..\\
N....S|.W...S|.W.N..W\\
E.N...|E.N...|E.N...S\\
.E..W.|.E..W.|.E..W..\\[2pt]
...S.N|...S.N|...S.W.\\
N...N.|..S.N.|..S...W\\
..WE..|W..E..|W...N..\\
N....S|.W...S|.W.N..W\\
E.N...|E.N...|E.N...S\\
.E..W.|.E..W.|.E..W..\\[2pt]
...S.N|...S.N|...S.W.\\
N...N.|..S.N.|..S...W\\
..WE..|W..E..|W...N..\\
N....S|.W...S|.W.N..W\\
.SN...|.SN...|.SN...S\\
o...WE|....WE|....W..\\
..W...|..W...|..W..W.\\
N..WN.|N..WN.|N..Wo.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 10 19 23 6 8
\certhead{$19\times23$ \quad $r,s=(1,5)$}
{\small $a_x=6,\ a_y=8$\par $b=6,\ (p_x,p_y)=(0,0)$\par}\smallskip
\certrows{
oE.E..|S.SE..|S.SE..S\\
.....S|.....S|.....S.\\
N.N...|.W..S.|.W.E...\\
E...WE|..W..E|..W...W\\
..N...|E..W..|E..SN..\\
.N..N.|..S.N.|..S...W\\
N..N..|.S.N..|.S..W.S\\
..W..W|..E..W|..E..S.\\[2pt]
N..W..|W...S.|W..E...\\
E...WE|.N...E|.N....W\\
..N...|E..W..|E..SN..\\
.N..N.|..S.N.|..S...W\\
N..N..|.S.N..|.S..W.S\\
..W..W|..E..W|..E..S.\\[2pt]
N..W..|W...S.|W..E...\\
E...WE|.N...E|.N....W\\
..N...|E..W..|E.E.N..\\
.N..N.|.E..N.|....S.W\\
N..N.E|...N.E|.N....S\\
E.N...|E.N...|E..W.S.\\
.E..N.|.E..N.|.E.E...\\
...N..|...N..|......W\\
N.N..W|N.N..W|N.N.N.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 11 20 20 7 7
\certhead{$20\times20$ \quad $r,s=(2,2)$}
{\small $a_x=7,\ a_y=7$\par $b=6,\ (p_x,p_y)=(5,0)$\par}\smallskip
\certrows{
.oE.E.E|..SE.E|..SE..S\\
N......|.S....|.S..E..\\
E..N.N.|...SN.|...S..S\\
..N..S.|W.S...|W.S..S.\\
.N.E...|E...W.|E..E...\\
N.....W|..S..W|..S...W\\
..W.N..|.S.N..|.S..N..\\[2pt]
N..N..W|..E..W|...W..W\\
E.N..S.|W...S.|WE..W.S\\
.E..S.E|.N...E|..E.E..\\
...S...|E..W..|E.....S\\
N....N.|..S.N.|..SN...\\
..W.N..|.S.N..|.S...W.\\[2pt]
N..N..W|..E..W|...N..W\\
..W..S.|W..E..|W.N...S\\
N..W...|.W..E.|.W..W..\\
E...W.N|..W..E|..W..W.\\
..N..W.|.S.W..|.S.W..W\\
.N....W|....N.|....N..\\
N..WN..|W.WN..|W.WN..W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Niu--Tang Patterns: two-dimensional matrices (continued)}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 12 20 21 7 7
\certhead{$20\times21$ \quad $r,s=(2,3)$}
{\small $a_x=7,\ a_y=7$\par $b=4,\ (p_x,p_y)=(5,3)$\par}\smallskip
\certrows{
E..SE.E|..SE.E|..SE..S\\
.E.....|E.....|E...E..\\
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\[2pt]
..S.W..|E..W..|E..W.S.\\
E....N.|..S.N.|..SE...\\
...WN..|.S.N..|.S....W\\
.N.E..W|..E..W|..E.N..\\
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\[2pt]
.E..W..|E..W..|E..WE..\\
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..Wo\\
N...E..|W..E..|W..E..S\\
o.N..E.|.N..E.|.N..E..\\
.N.....|N.....|N....E.\\
N..WN.N|..WN.N|..WN..o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 13 20 22 7 8
\certhead{$20\times22$ \quad $r,s=(2,4)$}
{\small $a_x=7,\ a_y=8$\par $b=3,\ (p_x,p_y)=(5,3)$\par}\smallskip
\certrows{
E..SE.E|..SE.E|..SE..S\\
.E.....|E.....|E...E..\\
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\
.E..W..|E..W..|E..WE..\\[2pt]
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\
.E..W..|E..W..|E..WE..\\[2pt]
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\
N....S.|W...S.|W...S.W\\
o.N...E|.N...E|.N....S\\
.W..W..|.S.W..|.S.W.S.\\
..W..N.|....N.|....S..\\
N..WN..|W.WN..|W.Wo..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 14 20 17 7 5
\certhead{$20\times17$ \quad $r,s=(2,5)$}
{\small $a_x=7,\ a_y=5$\par $b=3,\ (p_x,p_y)=(5,3)$\par}\smallskip
\certrows{
E..SE.E|..SE.E|..SE..S\\
.E.....|E.....|E...E..\\
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\[2pt]
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\
.E..W..|E..W..|E..WE..\\
...S.N.|..S.N.|..S...S\\
N...N..|.S.N..|.S.N...\\
..WE..W|..E..W|..E..W.\\[2pt]
N....S.|W...S.|W...S.W\\
E.N...E|.N...E|.N....S\\
.E..W..|E..W..|E..WE..\\
o.E..N.|.E..N.|.E....S\\
o...N..|...N..|...N...\\
.WoN..W|N.N..W|N.N..Wo\\
}
\end{minipage}
\par\vspace{8mm}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 15 21 21 7 7
\certhead{$21\times21$ \quad $r,s=(3,3)$}
{\small $a_x=7,\ a_y=7$\par $b=5,\ (p_x,p_y)=(1,1)$\par}\smallskip
\certrows{
o.S.SE.|.S.SE.|.S.S.So.\\
E.....E|.....E|.......W\\
...WE..|..WE..|..W.W..S\\
.N...E.|N...E.|N.E..W..\\
N..N...|S.N...|S...S.W.\\
E.N...S|.N...S|.N.....W\\
.E..W..|E..W..|E..W.N..\\[2pt]
...S.W.|..S.W.|..S.W..W\\
N...E.N|...E.N|.....W.S\\
..W..E.|.W..E.|.W.N.E..\\
N..N...|S.N...|S.N....S\\
E.N...S|.N...S|.N..N...\\
.E..W..|E..W..|E..W..W.\\[2pt]
...S.W.|..S.W.|..S.W..W\\
N...E.N|...E.N|.....W.S\\
..W..E.|.W..E.|.W.N..S.\\
N..N..E|..N..E|..N..S..\\
E.N.E..|.N.E..|.N.E...W\\
.E....S|N....S|N....S.S\\
...N...|..N...|..N.....\\
N.N..W.|WN..W.|WN..W.Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 16 21 22 7 8
\certhead{$21\times22$ \quad $r,s=(3,4)$}
{\small $a_x=7,\ a_y=8$\par $b=4,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..SE|.E..SE|.E.oo..S\\
...E...|..E...|..E..W..\\
.N...S.|N...S.|N...S.W.\\
N...S.N|...S.N|...S...W\\
..W..E.|.W..E.|.W...N..\\
N..W...|S.W...|S.W.N..W\\
E.E.N..|.E.N..|.E.N...S\\
...E..W|..E..W|..E..W..\\[2pt]
.N...S.|N...S.|N...S.W.\\
N...S.N|...S.N|...S...W\\
..W..E.|.W..E.|.W...N..\\
N..W...|S.W...|S.W.N..W\\
E.E.N..|.E.N..|.E.N...S\\
...E..W|..E..W|..E..W..\\[2pt]
.N...S.|N...S.|N...S.W.\\
N...S.N|...S.N|...S...W\\
..W..E.|.W..E.|.W...N..\\
N..W...|S.W...|S.W.N..W\\
E..SN..|.E.N..|.E.N...S\\
.E....W|...S.W|...S.W..\\
....W..|N.....|N.....W.\\
N.N..WN|..W.WN|..W.Wo.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 17 21 23 7 8
\certhead{$21\times23$ \quad $r,s=(3,5)$}
{\small $a_x=7,\ a_y=8$\par $b=5,\ (p_x,p_y)=(2,2)$\par}\smallskip
\certrows{
oE..S.S|E.E..S|E..S.S.S\\
...S...|....S.|.E......\\
N....W.|SN....|S...W.W.\\
..WE..S|...W.S|..N..S.W\\
N....S.|.W..S.|.W..S..S\\
E.N...E|..W..E|..W..E..\\
..S.W..|.S.W..|.S.W...S\\
E..E.N.|..E.N.|..E.N...\\[2pt]
.E..E..|W..E..|W..E..W.\\
...S..S|.N...S|.N...S.W\\
N....S.|N...S.|N...S..S\\
..W.S.E|..W..E|..W..E..\\
N.E....|.S.W..|.S.W...S\\
E..E.N.|..E.N.|..E.N...\\[2pt]
.E..E..|W..E..|W..E..W.\\
...S..S|.N...S|.N...S.W\\
N....S.|N...S.|N...S..S\\
..WE..E|..W..E|..W..E..\\
N....S.|.S.W..|.S.W...S\\
E.N....|S...W.|S...W.S.\\
.E..WE.|..N.E.|..N.E...\\
..E....|.W....|.W.....W\\
N..oN.N|..WN.N|..WN.N.o\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Niu--Tang Patterns: two-dimensional matrices (continued)}
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 18 22 22 8 8
\certhead{$22\times22$ \quad $r,s=(4,4)$}
{\small $a_x=8,\ a_y=8$\par $b=3,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..SE.|E..SE.|E..SE..S\\
...E....|.E....|.E...E..\\
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N....S\\
...E..W.|.E..W.|.E..WE..\\[2pt]
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N....S\\
...E..W.|.E..W.|.E..WE..\\[2pt]
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N...E.\\
....S.W.|..S.W.|..S.W..o\\
.N.....N|.....N|.....N..\\
N..W.WN.|.W.WN.|.W.WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 19 22 23 8 8
\certhead{$22\times23$ \quad $r,s=(4,5)$}
{\small $a_x=8,\ a_y=8$\par $b=3,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..SE.|E..SE.|E..SE..S\\
...E....|.E....|.E...E..\\
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N....S\\
...E..W.|.E..W.|.E..WE..\\[2pt]
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N....S\\
...E..W.|.E..W.|.E..WE..\\[2pt]
.N...S.N|...S.N|...S...S\\
N...S.N.|..S.N.|..S.N...\\
..W..E..|W..E..|W..E..W.\\
N..W...S|.W...S|.W...S.W\\
E.E.N...|E.N...|E.N....S\\
...E..W.|.E..W.|.E..WE..\\
.N..E..N|..E..N|..E....S\\
N.....N.|....N.|....N...\\
o.WN.N..|WN.N..|WN.N..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT large_families 20 23 23 8 8
\certhead{$23\times23$ \quad $r,s=(5,5)$}
{\small $a_x=8,\ a_y=8$\par $b=3,\ (p_x,p_y)=(3,3)$\par}\smallskip
\certrows{
E.E..SE.|E..SE.|E..So..So\\
...E....|.E....|.E...W...\\
.N...S.N|...S.N|...S..W.W\\
N...S.N.|..S.N.|..S.N...S\\
..W..E..|W..E..|W..E..W..\\
N..W...S|.W...S|.W...S.W.\\
E.E.N...|E.N...|E.N.....W\\
...E..W.|.E..W.|.E..W.N..\\[2pt]
.N...S.N|...S.N|...S.N..W\\
N...S.N.|..S.N.|..S.N...S\\
..W..E..|W..E..|W..E..W..\\
N..W...S|.W...S|.W...S.W.\\
E.E.N...|E.N...|E.N.....W\\
...E..W.|.E..W.|.E..W.N..\\[2pt]
.N...S.N|...S.N|...S.N..W\\
N...S.N.|..S.N.|..S.N...S\\
..W..E..|W..E..|W..E..W..\\
N..W...S|.W...S|.W...S.W.\\
E.E.N...|E.N...|E.N.....W\\
...E..W.|.E..W.|.E..W.N..\\
.N..E..N|..E..N|..E..N..W\\
N.....N.|....N.|....N..E.\\
o.WN.N..|WN.N..|WN.N..W.o\\
}
\end{minipage}
\par\medskip
\clearpage
\section{Niu--Tang Patterns: fixed-height periodic matrices}\label{app:strips}
For height $h$ each of the six entries repeats the six columns beginning at $a_x$ (zero-based), indicated by vertical bars. The row count is fixed. The label $r$ is the length residue modulo six. All remaining cells are fixed margins.\par\bigskip
\subsection*{Height 7}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 0 12 7 3 -1
\certhead{$12\times7$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
E.E|..SE.E|..o\\
...|E.....|.N.\\
.N.|.E..N.|N..\\
N..|S..N..|S.W\\
oE.|..N.E.|..o\\
...|.W....|.W.\\
N.N|..WN.N|..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 1 13 7 3 -1
\certhead{$13\times7$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
o.S|E..S.S|E..S\\
E..|..S...|..S.\\
..S|.S..W.|E...\\
E..|...S.W|...W\\
...|WE....|SN.o\\
.N.|....W.|..E.\\
N.o|N.N..W|.W.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 2 14 7 4 -1
\certhead{$14\times7$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
E.E.|.SE.E.|.S.S\\
...E|.....E|....\\
.N..|E..N..|..Wo\\
N.E.|..N.E.|N..S\\
o...|SN....|S.S.\\
.N..|...N..|....\\
N..W|.WN..W|.W.W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 3 15 7 4 -1
\certhead{$15\times7$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|.SE..S|.So.S\\
.E..|...E..|...S.\\
....|WE....|WE...\\
N.N.|..E.N.|....W\\
oE..|N..E..|N.N..\\
...N|.....N|....W\\
N.N.|.WN.N.|.WN.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 4 16 7 5 -1
\certhead{$16\times7$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E..So|E..SE.|E.E.o\\
.E...|..S...|....S\\
...SN|....SN|.N...\\
N....|.W.S..|.S.W.\\
..W.W|..S..W|....W\\
N....|W.....|W.N..\\
o.WN.|.W.WN.|oN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 5 17 7 5 -1
\certhead{$17\times7$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.SE.|E..SE.|E..S.S\\
E....|.E....|.E....\\
..S.N|...S.N|....W.\\
E..N.|.E..N.|..N..W\\
.E...|W.E...|WN...S\\
...N.|....N.|...W..\\
N.N..|WN.N..|WN..Wo\\
}
\end{minipage}
\par\medskip
\medskip
\subsection*{Height 8}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 6 12 8 3 -1
\certhead{$12\times8$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
ooE|..SE.E|..S\\
o..|.S....|.S.\\
.N.|...SN.|...\\
N..|WE....|W.W\\
E..|S...W.|S.S\\
.E.|..N.E.|...\\
...|.W....|.W.\\
N.N|..WN.N|..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 7 13 8 3 -1
\certhead{$13\times8$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
E..|SE..S.|So.S\\
..S|..E...|..S.\\
E..|E....W|E...\\
..S|.E.N..|...W\\
E..|..E..W|.N..\\
...|W...S.|W..W\\
.N.|.N....|.N..\\
N.o|N..W.W|N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 8 14 8 2 -1
\certhead{$14\times8$ \quad $r=2$}
{\small $a_x=2$\par}\smallskip
\certrows{
E.|.S.SE.|.SE..o\\
.E|.....E|....N.\\
..|..WE..|E..N..\\
N.|N....S|..N..W\\
E.|E.N...|.N...S\\
..|..S.W.|N..W..\\
.N|.....N|....W.\\
N.|.W.WN.|.WN..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 9 15 8 4 -1
\certhead{$15\times8$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E.oE|.E..SE|..S.S\\
..S.|...S..|E....\\
o...|N....S|...W.\\
.W.W|..WE..|.N..W\\
E...|W.S...|WE..S\\
..N.|E...N.|...S.\\
.N..|...W..|N....\\
N.oN|.N..WN|..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 10 16 8 5 -1
\certhead{$16\times8$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
o..SE|..S.SE|..S.S\\
.W...|E.....|E....\\
..WE.|...WE.|...W.\\
N....|SN....|SN..W\\
.SN..|..SN..|..S.S\\
o...W|E....W|E....\\
..W..|...W..|...W.\\
N..WN|.N..WN|.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 11 17 8 5 -1
\certhead{$17\times8$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
oo.E.|E..SE.|E..S.S\\
o.W..|..S...|.E....\\
E..SN|....SN|....W.\\
..S..|.W.S..|.SN..W\\
E...W|.E...W|..E..S\\
.E...|W.E...|W...S.\\
...N.|....N.|.N....\\
N.N..|WN.N..|Wo.W.W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 9}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 12 12 9 3 -1
\certhead{$12\times9$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
.S.|SE.E..|S.S\\
o..|.....S|...\\
..W|E.N...|.W.\\
N..|..S.W.|..W\\
o.W|.S...W|N..\\
E..|S..N..|S.W\\
.E.|..N.E.|..o\\
...|.W....|.W.\\
N.N|..WN.N|..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 13 13 9 3 -1
\certhead{$13\times9$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
o.S|E..S.S|E..S\\
E..|..S...|.E..\\
..S|.S..W.|...S\\
E..|...S.W|N...\\
...|W.S...|S.W.\\
.N.|E...W.|...W\\
N..|.E...W|.W.o\\
..W|...N..|..W.\\
N.o|N.N..W|N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 14 14 9 4 -1
\certhead{$14\times9$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|.SE..S|.SE.\\
..S.|....S.|...o\\
E...|W..S..|W.So\\
.E..|.W..E.|.S..\\
o..N|..W..E|...W\\
E.N.|.S.W..|.S.S\\
.E.E|....WE|....\\
....|..W...|..W.\\
N.N.|N..WN.|N..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 15 15 9 4 -1
\certhead{$15\times9$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|E..S.S|oE..S\\
.E..|..S...|..E..\\
..E.|E...W.|N...S\\
N...|.E...W|.S.S.\\
oE.N|...N.E|.....\\
...S|E.N...|..W.W\\
N...|.E..N.|N...S\\
..W.|...N..|..W..\\
N..W|N.N..W|N..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 16 16 9 5 -1
\certhead{$16\times9$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
o..SE|..S.SE|..S.S\\
.W...|.S....|.S...\\
o.W..|S..W..|S..W.\\
E..W.|..S.W.|..S.W\\
.E..W|.S...W|.S..o\\
...SE|...W.E|...W.\\
N....|E...W.|E...W\\
..W..|..N...|..N..\\
N..WN|.N..WN|.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 17 17 9 5 -1
\certhead{$17\times9$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
E..SE|..S.SE|.oE..S\\
.E...|.S....|.S.E..\\
...S.|S..W..|S....S\\
N....|.E..W.|..W.S.\\
..W.W|..E..W|.S.S..\\
N.E..|W...S.|S....W\\
o...S|.WE...|..W..S\\
.N...|.....W|...W..\\
N..W.|WN.N..|WN..Wo\\
}
\end{minipage}
\par\medskip
\medskip
\subsection*{Height 10}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 18 12 10 3 -1
\certhead{$12\times10$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
E..|S.SE..|S.S\\
..S|.....S|...\\
E..|.W.E..|.W.\\
.E.|..W.E.|..W\\
...|N.E...|N.o\\
N.N|...E.N|..S\\
E..|.W..E.|.S.\\
..N|..N..E|...\\
.N.|.N....|..W\\
N.o|N..WN.|N.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 19 13 10 3 -1
\certhead{$13\times10$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
E.E|..S.SE|..So\\
...|E.....|E...\\
.N.|...W.S|...W\\
N..|.N.E..|.N.o\\
..W|N...E.|N..S\\
N.E|..N..E|.E..\\
.S.|.N.E..|...S\\
o..|N....S|N...\\
..W|..N...|..W.\\
N..|WN..W.|Wo.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 20 14 10 4 -1
\certhead{$14\times10$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|E..S.S|E..S\\
..S.|..S...|..S.\\
E...|.S..W.|E...\\
...W|..E..W|...W\\
.N..|W..E..|SN..\\
N.E.|.N..E.|...W\\
E...|N.E...|.WE.\\
.E.N|....SN|...o\\
..E.|.N....|.N..\\
N..o|N..W.W|N..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 21 15 10 4 -1
\certhead{$15\times10$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|E.E..S|o.o.S\\
..S.|....S.|.W.S.\\
E..E|.N...E|..S..\\
..S.|E..W..|E...W\\
E...|..S.W.|..S.S\\
...W|.S...W|.S...\\
.N.E|...W.E|...W.\\
N...|E...W.|E...W\\
..W.|..N...|..N..\\
N.oN|.N..WN|.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 22 16 10 5 -1
\certhead{$16\times10$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E..SE|..S.SE|..S.S\\
.E...|.S....|.S...\\
...SE|...W.E|...W.\\
N....|E...W.|E...W\\
..WE.|..N.E.|..N..\\
N....|SN....|SN..W\\
E.N..|.E.N..|.E..S\\
..S.W|...S.W|...S.\\
.S...|N.....|N....\\
o..WN|..W.WN|..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 23 17 10 5 -1
\certhead{$17\times10$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
E.oE.|E..SE.|E.E..S\\
..S..|.E....|....S.\\
E...N|...S.N|.N....\\
.E.N.|..S.N.|.S.W.W\\
..E..|W..E..|S..S.S\\
N...S|.W...S|..S...\\
E.E..|..W.S.|E...W.\\
....S|N.E...|.E...W\\
.N...|.....W|...N..\\
N..W.|WN.N..|WoN..W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 11}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 24 12 11 3 -1
\certhead{$12\times11$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
o.E|.E..SE|..S\\
.W.|..E...|E..\\
oE.|N..E..|..S\\
..E|..S..N|...\\
N..|.S..N.|.W.\\
E..|S..N..|S.W\\
..S|..N..S|..o\\
E..|.W.E..|.W.\\
.E.|..W.E.|..W\\
...|N.....|N..\\
N.N|..WN.N|..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 25 13 11 3 -1
\certhead{$13\times11$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
E.E|..SE.E|..So\\
...|E.....|E...\\
.N.|.E..N.|...W\\
N.E|...N.E|.N..\\
E..|E.N...|.S.W\\
.E.|.E..N.|...S\\
...|S..N..|WE..\\
N..|..N..S|...S\\
..W|.W..S.|N...\\
N..|..W...|..W.\\
o.W|N..W.W|N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 26 14 11 4 -1
\certhead{$14\times11$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
E.E.|.SE.E.|.S.o\\
....|S.....|S.N.\\
.N..|.E.N..|.E.o\\
N..W|..E..W|...S\\
E...|W..E..|W.S.\\
..N.|.W..E.|.S..\\
.N.E|..W..E|...W\\
N...|.S.W..|.S.S\\
..WE|....WE|....\\
N...|..W...|..W.\\
ooN.|N..WN.|N..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 27 15 11 4 -1
\certhead{$15\times11$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|E..S.S|o.S.S\\
.E..|..S...|E....\\
...S|.S..W.|...W.\\
N...|..E..W|.N..W\\
..W.|W..E..|WE..S\\
N.E.|.N...S|...S.\\
E...|N...S.|N...o\\
..SN|..W..E|..W.S\\
E...|.S.W..|.S.S.\\
...W|....N.|.....\\
oN..|W.WN..|W.W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 28 16 11 5 -1
\certhead{$16\times11$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E.E..|SE.E..|SE..S\\
...E.|....E.|..E..\\
.N...|S.N...|S...S\\
N...S|.N...S|.N...\\
o.W..|.S.W..|.S.W.\\
E..W.|S...W.|S...W\\
..S.S|..N..S|..N..\\
E....|.N..S.|.N..W\\
...W.|W..S..|W..So\\
.N...|.W....|.W...\\
N..WN|..W.WN|..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 29 17 11 5 -1
\certhead{$17\times11$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
E..SE|.E..SE|..SE.o\\
.E...|..E...|E....S\\
...S.|N..E..|.E.E..\\
N...N|..S..N|.....S\\
..W.S|E...N.|E.N...\\
N.E..|...W.S|..S.W.\\
E..E.|.N.E..|E....W\\
..S..|N...E.|...W.S\\
E...N|..N..E|.N..S.\\
...W.|.N....|E..S..\\
oN..W|N..WN.|.oo..W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 12}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 30 12 12 3 -1
\certhead{$12\times12$ \quad $r=0$}
{\small $a_x=3$\par}\smallskip
\certrows{
E.E|..SE.E|..S\\
...|.S....|.S.\\
.N.|..E.N.|...\\
N..|W...S.|W.W\\
E..|SN....|S.S\\
.E.|...WE.|...\\
...|.W.S..|.W.\\
N.N|.E...N|..W\\
E..|S...W.|S.S\\
.E.|..N.E.|...\\
...|.W....|.Wo\\
N.N|..WN.N|.oo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 31 13 12 3 -1
\certhead{$13\times12$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
E..|SE.E..|So.S\\
..S|.....S|..S.\\
.S.|.SN...|.S..\\
o.E|....WE|...W\\
E..|..WE..|E..S\\
.E.|N...E.|.E..\\
...|S.W...|S..S\\
N..|...W.S|.E..\\
..W|.N.E..|...S\\
N..|N....S|N...\\
..W|..N...|..W.\\
N..|WN..W.|Wo.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 32 14 12 4 -1
\certhead{$14\times12$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
oE..|SE..S.|So.S\\
...S|..E...|..S.\\
N...|E....W|E...\\
o.W.|.E.N..|...W\\
E..W|..E..W|.N..\\
..S.|W...S.|W..W\\
E...|.W.S..|.W.S\\
.E.N|..S..N|..S.\\
...S|E...W.|E...\\
N...|.E...W|...W\\
..W.|...N..|.N..\\
N..W|N.N..W|N..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 33 15 12 4 -1
\certhead{$15\times12$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..o|E.E..S|o.S.S\\
..N.|....S.|.S...\\
.N.E|.N...E|...W.\\
N...|E..W..|E...W\\
..W.|.E..W.|..N..\\
N..W|...S.W|.N..W\\
E...|WE....|WE..S\\
..N.|..E.N.|..E..\\
.N..|N...S.|N...S\\
N..N|...S.N|...S.\\
..W.|.W....|.W...\\
N.oN|..W.WN|..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 34 16 12 5 -1
\certhead{$16\times12$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E.E..|SE.E..|SE..S\\
...E.|....E.|...S.\\
.N...|S.N...|SE...\\
N...S|.N...S|....W\\
o.W..|.S.W..|.SN..\\
o..W.|S...W.|S...W\\
.N.E.|..N.E.|..N..\\
N....|SN....|SN..W\\
E.N..|..SN..|..S.S\\
..S.W|E....W|E....\\
.S...|...W..|...W.\\
o..WN|.N..WN|.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 35 17 12 5 -1
\certhead{$17\times12$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.E..|SE.E..|SE..So\\
.W.E.|....E.|...S..\\
E...E|..N..E|.E...W\\
..N..|.N.E..|..E..S\\
.N..S|N....S|N...S.\\
N.E..|..W.S.|.S.S..\\
E....|W..S..|S....W\\
..SN.|.W..E.|..W..S\\
E...E|..W..E|...W..\\
...W.|E..N..|.N..W.\\
.N...|..N...|N....W\\
N..WN|.N..WN|..WN.o\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 13}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 36 13 13 3 -1
\certhead{$13\times13$ \quad $r=1$}
{\small $a_x=3$\par}\smallskip
\certrows{
E.o|E..SE.|E..S\\
.E.|.E....|.E..\\
..E|..E..N|...S\\
N..|.S..N.|..S.\\
E..|S..N..|W...\\
..S|..W..S|.W.W\\
E..|E..W..|E..S\\
..S|..S.W.|..S.\\
o..|.S...W|.S..\\
.WE|...N.E|...W\\
o..|.SN...|.S.S\\
.N.|....N.|....\\
N..|W.WN..|W.Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 37 14 13 4 -1
\certhead{$14\times13$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
oE.E|..SE.E|..So\\
....|.S....|E...\\
N.N.|..E.N.|...W\\
E...|W..E..|SN..\\
..N.|.N..E.|...W\\
.N..|N..S..|.W.S\\
N..N|..S..N|..S.\\
E.N.|.S..N.|.S..\\
..SE|...N.E|...W\\
E...|.SN...|.S.S\\
.E.E|....WE|....\\
....|..W...|..W.\\
N.N.|N..WN.|N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 38 15 13 4 -1
\certhead{$15\times13$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E.E.|.S.SE.|.S.So\\
...E|.....E|.....\\
.N..|..WE..|..W.W\\
N...|N...E.|N...S\\
..WN|..N..E|..W..\\
N.E.|.N..S.|E..W.\\
E...|N.E...|..S.W\\
.E.N|...E.N|....S\\
..E.|.W..E.|.W.S.\\
N...|S.N...|SE...\\
o..S|.N...S|....W\\
.W..|...W..|..N..\\
o.W.|WN..W.|WN..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 39 16 13 5 -1
\certhead{$16\times13$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
.SE..|S.SE..|S.S.S\\
o..E.|....E.|.....\\
E....|.WE...|.W.W.\\
..N.N|...E.N|..S.W\\
.N.E.|.W..E.|.S.E.\\
N...E|..W..E|....o\\
..W..|.S.W..|.SN..\\
N..WE|....WE|....W\\
E.E..|..WE..|..W.S\\
...E.|N...E.|N.E..\\
.N..E|..N..E|....S\\
N....|.N....|.N...\\
o.WN.|N..WN.|N..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 40 17 13 5 -1
\certhead{$17\times13$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.S.S|E..S.S|E.E..S\\
E....|.E....|...E..\\
...W.|S...W.|SN...S\\
.N..S|..N..S|.E.E..\\
N.E..|.N..S.|.....S\\
E..E.|N..S..|N.N...\\
.E..E|.E...N|.E..W.\\
..E..|..E.N.|...S.W\\
N..E.|N..E..|N....S\\
E...E|..S..N|..WE..\\
..N..|E...N.|E....S\\
.N...|...W..|..N...\\
N..WN|.N..WN|.N..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 41 18 13 6 -1
\certhead{$18\times13$ \quad $r=0$}
{\small $a_x=6$\par}\smallskip
\certrows{
oE.E..|SE.E..|SoE..S\\
.....S|.....S|...E..\\
N.N...|.SN...|.W...S\\
E...WE|....WE|..W.S.\\
..N...|E.N...|E..S..\\
.N..N.|..S.N.|..S..W\\
N..N..|.S.N..|.S...S\\
..W..W|..E..W|...W..\\
N..W..|W...S.|W.S.W.\\
E...W.|.W.S..|.S...W\\
..N..W|..S..W|...W.o\\
.N....|W.....|W...W.\\
N..WN.|.W.WN.|.WN..W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 14}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 42 14 14 4 -1
\certhead{$14\times14$ \quad $r=2$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|E.E..S|E..S\\
.E..|...E..|.E..\\
...S|.N...S|...S\\
N...|N...S.|N...\\
..W.|S.W...|S.W.\\
N.E.|...WE.|...W\\
E...|.WE...|.W.S\\
..SN|...E.N|..S.\\
o...|.W..E.|.S..\\
.W.N|..W..E|...W\\
E.N.|.S.W..|.S.S\\
.E.E|....WE|....\\
....|..W...|..W.\\
N.N.|N..WN.|N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 43 15 14 4 -1
\certhead{$15\times14$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E.E.|E..SE.|E..So\\
....|..S...|.E...\\
.N.N|...E.N|....W\\
N.E.|.W..E.|.SN..\\
E..E|..W..E|....W\\
..S.|E..W..|E.N..\\
E...|..S.W.|..S.W\\
...W|.S...W|.S..S\\
.N.E|...N.E|..E..\\
N...|.SN...|.S..S\\
.SN.|...SN.|...S.\\
o...|WE....|WE...\\
..W.|....W.|....W\\
N..W|N.N..W|N.N.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 44 16 14 5 -1
\certhead{$16\times14$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E..SE|.E..SE|.E..S\\
..S..|..E...|..E..\\
E..E.|N..E..|N...S\\
.E..E|.E...N|...S.\\
..E..|...SN.|.W...\\
N...S|N....S|..W.W\\
E..S.|..W.S.|N...S\\
..S..|W..S..|S.W..\\
.S..S|.W...S|...W.\\
o.E..|..WE..|.N..W\\
E....|WE....|W.S.S\\
.E.N.|...SN.|E....\\
...S.|N.....|...W.\\
N.o.N|..W.WN|.N..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 45 17 14 5 -1
\certhead{$17\times14$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.S.S|E.E..S|E.E..S\\
E....|....S.|....S.\\
...W.|SN....|SN....\\
.N..S|...W.S|...W.W\\
N.E..|.W.E..|.WE..S\\
E..E.|..W.E.|E..E..\\
.E...|N.E...|..S..S\\
...SN|....SN|....S.\\
N....|.W.S..|.WE...\\
o.W.N|..S..N|.....W\\
oE.N.|.S..N.|.W.N..\\
...S.|S..W..|S.W..W\\
N....|....W.|...N..\\
o.W.W|.WN..W|.WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 46 18 14 6 -1
\certhead{$18\times14$ \quad $r=0$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..SE.|E..SE.|E.E..S\\
.E....|.E....|....S.\\
...S.N|...S.N|.N....\\
N...N.|..S.N.|.S.W.W\\
..W.S.|W..E..|S.E..S\\
N.E...|.W...S|...E..\\
E....W|E.N...|.N...S\\
.E.N..|.E..W.|N...S.\\
...S.N|..E..N|..W..o\\
N...N.|E...N.|E..W.S\\
..WE..|.E.N..|.E.E..\\
N....N|..E..N|.....S\\
..W.N.|....N.|..N...\\
N..Wo.|WN.N..|WN..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 47 19 14 6 -1
\certhead{$19\times14$ \quad $r=1$}
{\small $a_x=6$\par}\smallskip
\certrows{
o.SE..|S.SE..|S.SE..S\\
E....S|.....S|.....S.\\
..S.S.|.W..S.|.W.E...\\
E....E|..W..E|..W...W\\
...W..|E..W..|E.E.N..\\
.N..N.|.E..N.|....S.W\\
N..N.E|...N.E|.N....S\\
E.N...|E.N...|E..W.S.\\
.E..W.|.E..W.|.E..S..\\
..E..W|...S.W|..E...W\\
N..E..|W.S...|W..E..S\\
E....S|.S..W.|.W...S.\\
..N...|.....W|..N....\\
oN..W.|W.WN..|WN..W.W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 15}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 48 15 15 4 -1
\certhead{$15\times15$ \quad $r=3$}
{\small $a_x=4$\par}\smallskip
\certrows{
E..S|.SE..S|.So.S\\
.E..|...E..|...S.\\
....|WE....|WE...\\
N.N.|..E.N.|....W\\
E...|W...S.|W.N..\\
..N.|.WE...|.W..W\\
.N.E|...E.N|..N..\\
N...|.N..E.|.N..W\\
..W.|N..S..|N.E.o\\
N..N|..S..N|....S\\
E.N.|.S..N.|.WE..\\
.E..|S..N..|S...S\\
...S|..W..S|.N...\\
N...|...W..|...W.\\
o.W.|WN..W.|WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 49 16 15 5 -1
\certhead{$16\times15$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E.E..|SE.E..|SE..S\\
...E.|....E.|...S.\\
.N..E|..N..E|..S..\\
N..S.|.N.E..|E...W\\
o.S..|N....S|.E..S\\
E...W|..WE..|...S.\\
.E...|WE....|WE...\\
...N.|..E.N.|....W\\
N.N..|N...S.|N.N..\\
E..SN|...S.N|..S.W\\
..S..|.W..E.|.S..o\\
o...N|..W..E|...W.\\
.W.N.|E..N..|E...W\\
..W..|..N...|..N..\\
N..WN|.N..WN|.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 50 17 15 5 -1
\certhead{$17\times15$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.SE.|.S.SE.|.S.S.S\\
E...E|.....E|......\\
.E...|..W.S.|..W.W.\\
...N.|N.E...|N..S.W\\
N.N.E|...E.N|.E..E.\\
E..S.|.N..E.|...S.o\\
..S..|N..S..|N....S\\
E...N|.E...N|..WE..\\
.E.N.|..E.N.|..S..S\\
..E..|W..E..|W...S.\\
N..E.|.W..E.|.W.S..\\
E...E|..W..E|.E...W\\
..N..|E..N..|...S.S\\
.N...|..N...|N.....\\
N..WN|.N..WN|..W.Wo\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 51 18 15 6 -1
\certhead{$18\times15$ \quad $r=0$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..SE.|E.E..S|E.E..S\\
.E....|....S.|....S.\\
...S.N|.N...E|.N....\\
N...N.|.S.W..|.S.W.W\\
..W.S.|S...W.|S.E..S\\
N.E...|..W..S|....S.\\
E....W|.S.W..|.W.S..\\
..SN.E|....WE|.E...W\\
.S..S.|..WE..|...S.S\\
o.E...|N....S|N.....\\
o....W|..W.S.|..W.W.\\
.N.N..|N.E...|N.E..W\\
N...SN|....SN|....So\\
..W...|.N....|.N....\\
N..W.W|N..W.W|N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 52 19 15 6 -1
\certhead{$19\times15$ \quad $r=1$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..SE.|E..SE.|E..SE.o\\
..S...|..S...|.E....S\\
E..E.N|...E.N|..E..S.\\
.E..E.|.W..E.|.S.E...\\
...S..|S.W...|S.....W\\
N....S|...W.S|..W.N..\\
..W.S.|.N..S.|E..W..W\\
N.E...|N..S..|.E..W.S\\
.S...W|..S..W|..E..S.\\
o..N..|W..E..|W..E...\\
E.N..S|.W...S|.W....W\\
..S.S.|..W.S.|..W.N..\\
E.....|W..S..|W..W..W\\
...W..|.W....|.W..N..\\
oN..WN|..W.WN|..WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 53 20 15 7 -1
\certhead{$20\times15$ \quad $r=2$}
{\small $a_x=7$\par}\smallskip
\certrows{
E..SE..|SE..S.|SE.E..S\\
..S...S|..E...|.....S.\\
.S...S.|E....W|E.N....\\
o..W...|..SN..|..S.W.W\\
E...W.N|...E.N|...E..S\\
..N..N.|.W..E.|.W..E..\\
.N..N..|S.N...|S.W...S\\
N..N..S|.N...S|...W.S.\\
E.N..S.|.S.W..|.W..S..\\
.E..S..|S...W.|S.W...W\\
..E..E.|..N.E.|...W..S\\
N..E...|.W.S..|.W..W..\\
E....SN|.E...N|..N..W.\\
..N....|....W.|.N....W\\
oN..W.W|N.N..W|N..WN.o\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 16}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 54 16 16 5 -1
\certhead{$16\times16$ \quad $r=4$}
{\small $a_x=5$\par}\smallskip
\certrows{
E.E.E|..SE.E|..S.S\\
.....|.S....|.S...\\
.N.N.|..E.N.|...W.\\
N.E..|W...S.|W...W\\
E..E.|.W.S..|.WN..\\
..S.E|..S..N|..S.W\\
E....|.S..N.|.S..S\\
...W.|S..N..|S.E..\\
.N.E.|..N.E.|....S\\
N....|.W.S..|.W.S.\\
..W.N|..S..N|..S..\\
N..N.|E...N.|E...W\\
E.N..|.E.N..|.E..S\\
.E..N|..E..N|..E..\\
...N.|....N.|...E.\\
N.N..|WN.N..|WN..o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 55 17 16 5 -1
\certhead{$17\times16$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
oE..S|E..S.S|E..S.S\\
..E..|..S...|..S...\\
N...S|.S..W.|.S..W.\\
E..S.|..E..W|...S.W\\
.E...|W..E..|W.S..S\\
..E..|.W..E.|.S..S.\\
N...N|..W..E|..E...\\
E..N.|.S.N..|.S...W\\
..N..|S.N...|S..N..\\
.N..S|.E..W.|..W..W\\
N.E..|...S.W|...W.S\\
E....|W.S...|WN.E..\\
.E.N.|.S..N.|.S...S\\
...S.|S..W..|S.N...\\
N....|....W.|....W.\\
o.W.W|.WN..W|.WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 56 18 16 6 -1
\certhead{$18\times16$ \quad $r=0$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..SE.|E..SE.|E.E..S\\
.E....|.E....|....S.\\
...S.N|..E..N|.N....\\
N...N.|.S..N.|.S.W.W\\
..WE..|S..N..|S.E..S\\
N...E.|..N.E.|....S.\\
E.N..E|.N...E|.N....\\
..S.S.|.S.W..|.S.W.W\\
E....E|....WE|..E..S\\
...W..|.SN...|.S..S.\\
.N..N.|...SN.|...S..\\
N..W..|WE....|WE...W\\
E...W.|S...W.|S.E..S\\
..N.E.|..N.E.|....S.\\
.N....|.W....|.WE...\\
N.oN.N|..WN.N|.o.o.W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 57 19 16 6 -1
\certhead{$19\times16$ \quad $r=1$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..S.S|E.E..S|E.E..So\\
.E....|....S.|....S..\\
....WE|.N...E|.N....W\\
N.N...|E..W..|E..W.So\\
E.E.N.|.E..N.|.E..S..\\
...E..|S..N..|S.E...W\\
.N...S|..N.E.|....S.S\\
N...S.|.W.S..|.W.S...\\
..W..E|..S..N|..S..W.\\
N..W..|.S..W.|E.....W\\
E..SN.|...S.W|...WN..\\
..S...|W.S...|SN..S.W\\
E...W.|E...W.|...S..S\\
.E...W|.E...W|.W...S.\\
...N..|...N..|..W.S..\\
N.N..W|N.N..W|N.oo..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 58 20 16 7 -1
\certhead{$20\times16$ \quad $r=2$}
{\small $a_x=7$\par}\smallskip
\certrows{
E..SE..|SE..S.|SE.E..S\\
..S...S|...S..|....E..\\
.S...S.|..S..W|.SN...S\\
o..W...|W..E..|S.E..S.\\
E...WE.|.W..E.|....S..\\
..N...E|..W..E|.N....W\\
.N..N..|.S.W..|.S.W..S\\
N..WE..|S...W.|S...W..\\
E.E..E.|..W.E.|..W..W.\\
...E..E|...W.E|...W..W\\
.N...S.|.N..S.|.N..N..\\
N...S..|N..S..|N..W..W\\
..W...N|.E...N|.E..W.S\\
N..W.N.|...SN.|...S.S.\\
E...W..|N.....|N......\\
.oN..WN|..W.WN|..W.W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 59 21 16 7 -1
\certhead{$21\times16$ \quad $r=3$}
{\small $a_x=7$\par}\smallskip
\certrows{
oE..S.S|E.E..S|E.E.E..S\\
...S...|....S.|......S.\\
N....W.|SN....|SN.N....\\
..W.S.S|...W.S|..S..W.W\\
N.E....|.W..S.|.S.N...S\\
E....W.|S.W...|S.E..W..\\
.E.N..S|...W.S|...E..W.\\
..E..S.|.N..S.|.N...S.W\\
N...S..|N..S..|N...S..S\\
E..S..N|.E...N|..W..E..\\
..S..N.|..E.N.|.S.W...S\\
o...N..|W..E..|S...W.S.\\
.W.W.E.|.W..E.|..W.E...\\
E...W.E|..N..E|...W...W\\
..N....|.N....|.N...N..\\
oN..WN.|N..WN.|N..WN..W\\
}
\end{minipage}
\par\medskip
\clearpage
\subsection*{Height 17}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 60 17 17 5 -1
\certhead{$17\times17$ \quad $r=5$}
{\small $a_x=5$\par}\smallskip
\certrows{
o.S.S|.SE..S|E.o.E.\\
E....|....S.|...W.o\\
...W.|W..S..|SN...S\\
.N..S|.W...S|...W..\\
N.E..|..W.S.|.W..W.\\
E....|W..S..|S.N..W\\
..SN.|.W..E.|.N...S\\
E...E|..W..E|...W..\\
...W.|E..N..|.N..W.\\
.N.E.|..N.E.|N..S.W\\
N....|SN....|S.S..S\\
E.N..|..SN..|....S.\\
..S.W|.S...W|.WE...\\
E...E|...W.E|.....W\\
...W.|E...W.|.N.N..\\
.N...|..N...|N....W\\
N..WN|.N..WN|..WN.o\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 61 18 17 6 -1
\certhead{$18\times17$ \quad $r=0$}
{\small $a_x=6$\par}\smallskip
\certrows{
E..SE.|.S.SE.|.S.o.S\\
.E....|S.....|S.N...\\
..E..S|..W..S|..S.W.\\
N...S.|.S.W..|.S...W\\
E..S..|S...W.|S..N..\\
.E..E.|..W.E.|..W..W\\
o.E..E|...W.E|...W.S\\
E..E..|.N.E..|.N..S.\\
..S.E.|N...E.|N..S..\\
E.....|S.W...|SE...W\\
.E.N..|.E.N..|...S.S\\
...S.W|...S.W|.E....\\
N.....|W.S...|W...W.\\
..W.N.|.S..N.|.SN..W\\
N..N.E|...N.E|....So\\
..W...|..W...|..W...\\
N..WN.|N..WN.|N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 62 19 17 6 -1
\certhead{$19\times17$ \quad $r=1$}
{\small $a_x=6$\par}\smallskip
\certrows{
oE.E..|S.SE..|S.SE..S\\
.....S|.....S|....E..\\
N.N...|.W..S.|.W.S..S\\
E...WE|..W..E|..S..S.\\
..N...|.S.W..|.S..S..\\
.N..N.|..E.N.|..E...W\\
N..N..|W...S.|W...S.S\\
E.N..E|.N...E|.N.....\\
..S.W.|.S.W..|.S.W.W.\\
E..E..|S...W.|S...S.W\\
..S.E.|..W.E.|..W...S\\
E....E|...W.E|...W.S.\\
...W..|.N.E..|.N..S..\\
.N..N.|N...E.|N.E...W\\
N..N.E|..N..E|....S.S\\
..W...|.N....|.N.....\\
N..WN.|N..WN.|N..W.Wo\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 63 20 17 7 -1
\certhead{$20\times17$ \quad $r=2$}
{\small $a_x=7$\par}\smallskip
\certrows{
E.oo.S.|SE..S.|SE.E..S\\
..S.S..|...S..|....E..\\
E.....W|.E...W|..N...S\\
...WE..|W.E...|WN...S.\\
.N...E.|.S..N.|.S.W...\\
N..W...|S..N..|S...W.W\\
E...W.S|..N..S|..N...S\\
..N.E..|.N..S.|.N..W..\\
.N...E.|N..S..|N.E..W.\\
N..N..E|..S..N|....S.W\\
..W..S.|.S..N.|.N....S\\
N..W...|S..N..|W..W.S.\\
E...WE.|..N.E.|.N..S..\\
..N....|.W.S..|N..S..W\\
.N..W.N|.E...N|.E....S\\
N....W.|....W.|....W..\\
o.WN..W|N.N..W|N.N..Wo\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 64 21 17 7 -1
\certhead{$21\times17$ \quad $r=3$}
{\small $a_x=7$\par}\smallskip
\certrows{
E..S.S.|SE.E..|SE..SE.o\\
.E.....|.....S|..E....S\\
....W.W|E.N...|E..E..S.\\
N.N.E..|..S.W.|.E..E...\\
E..S..N|...E.N|..E....W\\
..S..N.|.W..E.|.S.E.N..\\
.S..W.E|..N..E|.....S.W\\
o.E..W.|.N.E..|..W.S..S\\
E..E.E.|N...E.|N..S.E..\\
.E.....|S.W...|SE.....S\\
..E.N..|.E.N..|...SN...\\
N...S.W|..E..W|..S...W.\\
E..S...|W..E..|W...W..W\\
..S..N.|.W..E.|.W.S.W.S\\
E...N.E|..N..E|.E....S.\\
...W...|.N....|....W...\\
oN..WN.|N..WN.|N.N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT strip_families 65 22 17 8 -1
\certhead{$22\times17$ \quad $r=4$}
{\small $a_x=8$\par}\smallskip
\certrows{
E..SE..S|.SE..S|.SE.E..S\\
..S..E..|...E..|......S.\\
E..E....|W.S...|W.SN....\\
.E..E.N.|.S..N.|.S...W.W\\
..E..E.E|...N.E|...WE..S\\
N..E....|.SN...|.S.S..S.\\
E...E.N.|...SN.|.....S..\\
..N...S.|WE....|W.WE...W\\
.N...S..|S...W.|S.S..S.S\\
N..W..E.|..N.E.|....S...\\
E...W...|.WE...|.WE...W.\\
..N..N.N|...E.N|...E...W\\
.N..W.E.|.N..E.|.N...N.o\\
N.E..W..|N..S..|N.E.N..S\\
o...S.SN|.E...N|....S.S.\\
.N......|....W.|.N......\\
N..W.W.W|N.N..W|N..W.W.W\\
}
\end{minipage}
\par\medskip
\clearpage
\section{Niu--Tang Patterns: finite base matrices}\label{app:finite}
These fifteen boards fill the gaps $7\le h\le\ell\le11$. They do not require repetition.\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 0 7 7 -1 -1
\certhead{$7\times7$}
\certrows{
oE..S.S\\
...S...\\
N....Wo\\
..W.S.S\\
N.E....\\
o....W.\\
.WoN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 1 8 7 -1 -1
\certhead{$8\times7$}
\certrows{
E.E..S.S\\
....S...\\
.N....Wo\\
N..WE..S\\
oE....S.\\
...N....\\
N.N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 2 9 7 -1 -1
\certhead{$9\times7$}
\certrows{
E..SE..So\\
.E....S..\\
..E..S..W\\
N...S...S\\
E..S..W..\\
..S....W.\\
oo..WN..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 3 10 7 -1 -1
\certhead{$10\times7$}
\certrows{
E..S.S.SE.\\
.E.......o\\
o...W.W..o\\
E.N..S.WN.\\
.E.E....So\\
......W...\\
N.N.N..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 4 11 7 -1 -1
\certhead{$11\times7$}
\certrows{
E..SE..SE.o\\
.E...E....S\\
..E....SE..\\
N...N.....S\\
E..N..W..S.\\
..N....W...\\
oN..WN..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 5 8 8 -1 -1
\certhead{$8\times8$}
\certrows{
E..S.o.S\\
.E..N...\\
..E...W.\\
N...N..W\\
E..N...S\\
..N..W..\\
.N....W.\\
N..WN..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 6 9 8 -1 -1
\certhead{$9\times8$}
\certrows{
E.oE.E..o\\
..S....N.\\
E...N.N..\\
...W.S..W\\
.N.E..N..\\
N...E...W\\
..W...N..\\
N..WoN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 7 10 8 -1 -1
\certhead{$10\times8$}
\certrows{
.o.SE.E..S\\
N.......S.\\
..W.SN....\\
N.E....W.W\\
o....W.S.S\\
.W.N.E....\\
..W.....W.\\
N..WN.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 8 11 8 -1 -1
\certhead{$11\times8$}
\certrows{
E..SE.oE..S\\
.E....S..S.\\
..E..S.E...\\
N...S.....W\\
E..S..W.N..\\
..S..S.W..W\\
E..E....N..\\
.oo.o.WN..W\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 9 9 9 -1 -1
\certhead{$9\times9$}
\certrows{
E.E..SE.o\\
...E....o\\
.N...S.N.\\
N..E..N..\\
..W..S..W\\
N..E..N..\\
..W.E...W\\
N.....N..\\
o.WN.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 10 10 9 -1 -1
\certhead{$10\times9$}
\certrows{
E.E..SE.o.\\
....S....W\\
oN...E.N.o\\
E..W..E..S\\
.E..W..E..\\
...S.N...S\\
N...N...S.\\
..W...W...\\
N..WN..W.W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 11 11 9 -1 -1
\certhead{$11\times9$}
\certrows{
oE..SE.E..S\\
...S.....S.\\
N....SN....\\
..W.S...W.W\\
N.E...N...S\\
o....W..W..\\
.W.N..N..W.\\
..W..N....W\\
N..WN..WN.o\\
}
\end{minipage}
\par\vspace{5mm}
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 12 10 10 -1 -1
\certhead{$10\times10$}
\certrows{
E.E..SE..S\\
...E...E..\\
.N...S...S\\
N...S.N...\\
..W..E..W.\\
N..W...S.W\\
E..SN...E.\\
.E....W..o\\
....W..N..\\
N.N..WN..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 13 11 10 -1 -1
\certhead{$11\times10$}
\certrows{
o.S.SE..S.S\\
E.....E....\\
...W.S...W.\\
.N.E...N..W\\
N....SN...S\\
E.N.....W..\\
.E..W.N..W.\\
...S.WE...W\\
N.......N..\\
o.W.WN.N..W\\
}
\end{minipage}
\hfill
\begin{minipage}[t]{.315\linewidth}
% CERT finite_boards 14 11 11 -1 -1
\certhead{$11\times11$}
\certrows{
oE..oE..S.S\\
...N..E....\\
N.N.E....Wo\\
E..S..SN..S\\
.E..E...E..\\
...S...W..S\\
N....N..E..\\
..W.W..W..S\\
N...SN...S.\\
..W....W...\\
N..W.Wo.W.W\\
}
\end{minipage}
\par\medskip
\clearpage
\section{Finite transfer ledger}\label{app:transfer}
The initial scalar lists start at the auxiliary length zero and end at the second endpoint of the full-vector repetition. They are not the only checks: the transfer programs compare all reachable masks and normalized costs at both endpoints.\par\medskip
\textbf{Height 1.}\par\smallskip
\begin{tabular}{@{}r|rr@{}}
$\ell$ & 0 & 1\\
$f_\ell$ & 0 & 1\\
\end{tabular}\par\medskip
\textbf{Height 2.}\par\smallskip
\begin{tabular}{@{}r|rrrr@{}}
$\ell$ & 0 & 1 & 2 & 3\\
$f_\ell$ & 0 & 2 & 3 & 5\\
\end{tabular}\par\medskip
\textbf{Height 3.}\par\smallskip
\begin{tabular}{@{}r|rrrrrr@{}}
$\ell$ & 0 & 1 & 2 & 3 & 4 & 5\\
$f_\ell$ & 0 & 3 & 5 & 7 & 9 & 11\\
\end{tabular}\par\medskip
\textbf{Height 4.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrrrr@{}}
$\ell$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$f_\ell$ & 0 & 4 & 6 & 9 & 11 & 14 & 17 & 20 & 22 & 25 & 28\\
$\ell$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19 & 20 & \\
$f_\ell$ & 30 & 33 & 36 & 39 & 41 & 44 & 47 & 50 & 52 & 55 & \\
\end{tabular}\par\medskip
\textbf{Height 5.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrrrr@{}}
$\ell$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$f_\ell$ & 0 & 5 & 8 & 11 & 14 & 18 & 21 & 24 & 28 & 31 & 34\\
$\ell$ & 11 & 12 & 13 & 14 &  &  &  &  &  &  & \\
$f_\ell$ & 38 & 41 & 44 & 48 &  &  &  &  &  &  & \\
\end{tabular}\par\medskip
\textbf{Height 6.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrrrr@{}}
$\ell$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$f_\ell$ & 0 & 6 & 9 & 13 & 17 & 21 & 25 & 29 & 33 & 37 & 41\\
\end{tabular}\par\medskip
\section*{Verification totals}
\begin{tabular}{lr}\toprule
Two-dimensional families&21\\
Fixed-height families&66\\
Finite base boards&15\\
Geometric perimeter audit&5,862,256\\
Surviving rectangles&0\\
Full-vector transfer repetitions&6\\\bottomrule
\end{tabular}
\par\medskip
All matrices in Appendices A--C can be decoded from their printed symbols and repeat metadata. The machine-readable copies and explicit transfer programs are supplied to allow direct reproduction. The separate single-bulk certificates provide the additional phase and core-preservation checks.

\clearpage
\section{Restricted tiling transfer ledger}\label{app:tiling}
For each height, the following list gives the minimum number of opened boundary singletons at the indicated positive widths, using the restricted transfer of Section~\ref{sec:optimaltiling}. The finite-state repetitions in that section are repetitions of the entire unfinished vectors, not just these minima. The companion directory \texttt{review\_derived/tiling\_vectors/} records both endpoints for every height. The state columns are next-column occupancy, pending horizontal deletions, open-pair mask, and normalized singleton cost. Masks use increasing row/level order and the same lexicographic pair order as in Section~\ref{sec:transfer}.
\par\bigskip
\textbf{Height 1.}\par\smallskip
\begin{tabular}{@{}r|rrr@{}}
$\ell$ & 1 & 2 & 3\\
$e_{\min}$ & 1 & 2 & 3\\
\end{tabular}\par\smallskip
\medskip
\textbf{Height 2.}\par\smallskip
\begin{tabular}{@{}r|rrrrr@{}}
$\ell$ & 1 & 2 & 3 & 4 & 5\\
$e_{\min}$ & 2 & 1 & 3 & 2 & 4\\
\end{tabular}\par\smallskip
\medskip
\textbf{Height 3.}\par\smallskip
\begin{tabular}{@{}r|rrrr@{}}
$\ell$ & 1 & 2 & 3 & 4\\
$e_{\min}$ & 3 & 3 & 3 & 3\\
\end{tabular}\par\smallskip
\medskip
\textbf{Height 4.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrrr@{}}
$\ell$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$e_{\min}$ & 4 & 2 & 3 & 1 & 2 & 3 & 4 & 2 & 3 & 4\\
\end{tabular}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrr@{}}
$\ell$ & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19\\
$e_{\min}$ & 2 & 3 & 4 & 5 & 3 & 4 & 5 & 6 & 4\\
\end{tabular}\par\smallskip
\medskip
\textbf{Height 5.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrr@{}}
$\ell$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9\\
$e_{\min}$ & 5 & 4 & 3 & 2 & 4 & 3 & 2 & 4 & 3\\
\end{tabular}\par\smallskip
\medskip
\textbf{Height 6.}\par\smallskip
\begin{tabular}{@{}r|rrrrrrrrrr@{}}
$\ell$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
$e_{\min}$ & 6 & 3 & 3 & 3 & 3 & 3 & 3 & 3 & 3 & 3\\
\end{tabular}\par\smallskip
\medskip
All fifty values agree with the budget in the proof of Theorem~\ref{thm:optimaltiling}. In the companion endpoint files, equality after normalization includes equality of the complete finite support; unlisted states have infinite cost. The two endpoint minima differ by the recorded gain. The finite endpoint calculation and the fixed unfinished and final transitions imply the infinite recurrence.
\clearpage
\section{Height-four gluing and potential certificates}\label{app:heightfour}
The matrices below use the elbow encoding of Section~\ref{sec:criteria}. For these five blocks the opening rule is unchanged. The verifier compares their printed rows to the reconstructed source data and checks all outlines in each block.\par\bigskip
\begin{minipage}[t]{.22\linewidth}
% REVIEW BLOCK 2
\certhead{$2\times4$}
\certrows{
o.\\
.W\\
.S\\
o.\\
}
\par\smallskip $d=6,\ e=2$
\end{minipage}
\hfill
\begin{minipage}[t]{.22\linewidth}
% REVIEW BLOCK 3
\certhead{$3\times4$}
\certrows{
oo.\\
..W\\
N..\\
o.W\\
}
\par\smallskip $d=9,\ e=3$
\end{minipage}
\hfill
\begin{minipage}[t]{.22\linewidth}
% REVIEW BLOCK 4
\certhead{$4\times4$}
\certrows{
o..S\\
.W..\\
..W.\\
N..W\\
}
\par\smallskip $d=11,\ e=1$
\end{minipage}
\hfill
\begin{minipage}[t]{.22\linewidth}
% REVIEW BLOCK 5
\certhead{$5\times4$}
\certrows{
o.S.S\\
E....\\
...W.\\
oN..W\\
}
\par\smallskip $d=14,\ e=2$
\end{minipage}
\par\bigskip
\begin{minipage}[t]{.22\linewidth}
% REVIEW BLOCK 11
\certhead{$11\times4$}
\certrows{
E..SoE..S.S\\
.E....E....\\
....W....W.\\
N.N..WoN..W\\
}
\par\smallskip $d=30,\ e=2$
\end{minipage}

\par\bigskip
The width-four and width-eleven blocks have both vertical boundaries retained, while the other three have the right boundary retained. The eleven remainder recipes in Section~\ref{sec:heightfour} use only these seams. The direct verification counts for the five blocks are as follows.
\begin{center}\small
\begin{tabular}{rrrrr}\toprule
Width&Deletions&Singletons&Perimeters&Survivors\\\midrule
2&6&2&30&0\\
3&9&3&60&0\\
4&11&1&100&0\\
5&14&2&150&0\\
11&30&2&660&0\\
\bottomrule\end{tabular}
\end{center}
\bigskip
\textbf{Integer-potential certificate.} The file \texttt{height\_four\_potential.tsv} in \texttt{review\_derived/} lists the 1,024 integer values of $P$ in increasing mask order, with the pair convention of Section~\ref{sec:transfer}. The generation rule in Section~\ref{sec:heightfour} uses eleven simultaneous updates from zero. The computed potential has minimum zero and maximum thirty. All 16 initial inequalities and all 379,665 legal labelled transition inequalities are tested; none fails. The runner compares every entry of the serialized potential against the newly generated vector. Neither the calculation of the potential nor its verification assumes a tiling structure for the lower bound.

\end{document}